\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{143C69}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={Samuil Petkov},pdftitle={Exact Nonnegative Rank of Regular n-Gon Slack Matrices for 25 to 32 Sides}]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\one}{\mathbf{1}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\rankp}{\operatorname{rank}_{+}}
\newcommand{\xc}{\operatorname{xc}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\sgn}{\operatorname{sgn}}

\title{Exact Nonnegative Rank of Regular $n$-Gon Slack Matrices for $25 \le n \le 32$}

\author{Samuil Petkov\thanks{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France. ORCID: \href{https://orcid.org/0009-0009-9889-253X}{0009-0009-9889-253X}. Email: \texttt{samuil.petkov@phys.ens.psl.eu}.}}

\date{December 15, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $S_n$ be the slack matrix of the regular $n$-gon, with entries $S_n(i,j) = \cos(\pi/n) - \cos((2i+1-2j)\pi/n)$ for $0 \le i,j < n$. Vandaele, Gillis, Glineur and Tuyttens conjectured that the logarithmic upper bound $U(n)$ of Vandaele, Gillis and Glineur is the real nonnegative rank of $S_n$ for every $n\ge3$. The first six unresolved orders were $25$ through $30$. We give a computer-assisted proof that
\[
  \rankp(S_n) = 10 \qquad \text{for all } n \in \{25, 26, 27, 28, 29, 30, 31, 32\}.
\]
Together with the known cases, this proves the formula through $n=32$. The first remaining case is $n=33$. The upper bound follows from $6{,}540$ polynomial identities. For the lower bound we show that a factorization of inner dimension at most nine would give a bounded lift with nine facets in dimension four or five. In dimension four we extend Holden's modular Pl\"ucker obstruction to the case where a given active set can be disjoint from several others. In dimension five we give rational realizations of all $322$ combinatorial types of simplicial $5$-polytopes on nine vertices. Two satisfiability solvers check that the planar shadow of a bounded $5$-polytope with at most nine facets has at most $29$ vertices. It follows that every convex $30$-gon has extension complexity at least $10$. For $25\le n\le29$ the vertex count alone leaves open the possibility of a lift. We prove that a determinant inequality for generic shadows persists in the limit, even if the lift is nonsimple. An exhaustive search then excludes all $15$ possible pairs of shadow length and polygon order. The search needs only a test for strict positivity, which we implement in integer arithmetic. The ancillary program checks the supplied witnesses. Reproducing the exhaustive searches requires the separate solver programs.
\end{abstract}


\section{Introduction and Main Results}

How many facets does a polyhedron need if its projection onto the plane is a given regular polygon? We use the equivalent problem of factoring the slack matrix.

For a nonnegative matrix $X \in \R_{\ge 0}^{m \times n}$, its \emph{real nonnegative rank} is
\[
  \rankp(X) := \min\bigl\{r \ge 0 : X = WH,\ W \in \R_{\ge 0}^{m \times r},\ H \in \R_{\ge 0}^{r \times n}\bigr\}.
\]
Yannakakis's factorization theorem~\cite{Yannakakis1991} identifies $\rankp(S(P))$ with the \emph{linear extension complexity} $\xc(P)$ of a convex polytope $P$. This is the least number of facets of a polyhedron $Q$ admitting an affine projection onto $P$. For a regular $n$-gon, set $\theta = \pi/n$ and $c = \cos\theta$. Write $P_n = \conv\{b_0, \dots, b_{n-1}\} = \{x \in \R^2 : a_i^T x \le c\}$, where
\[
  a_i = \bigl(\cos((2i+1)\theta),\ \sin((2i+1)\theta)\bigr), \qquad
  b_j = \bigl(\cos(2j\theta),\ \sin(2j\theta)\bigr), \qquad 0 \le i,j < n.
\]
The canonical slack matrix $S_n \in \R_{\ge 0}^{n \times n}$ has entries
\begin{equation}\label{eq:Sn-def}
  S_n(i,j) = c - a_i^T b_j = \cos\theta - \cos\bigl((2i+1-2j)\theta\bigr)
           = 2\sin\frac{t\pi}{n}\sin\frac{(t+1)\pi}{n},
\end{equation}
where $t = (i-j) \bmod n \in \{0,\dots,n-1\}$.

Ben-Tal and Nemirovski~\cite{BenTalNemirovski2001} developed logarithmic extended formulations for second-order cones. Fiorini, Rothvo\ss, and Tiwary~\cite{FioriniRothvossTiwary2012} proved that $\xc(P_n) = O(\log n)$. Vandaele, Gillis, Glineur, and Tuyttens~\cite[\S6.2, Conjecture~2]{VGGT2016} proposed a formula for the exact value. Vandaele, Gillis, and Glineur~\cite[Theorem~3]{VGG2017} then constructed trigonometric factorizations giving $\rankp(S_n) \le U(n)$ for every $n\ge3$, where $k=\lceil\log_2 n\rceil$ and
\begin{equation}\label{eq:Un}
  U(n) := \begin{cases}
    2k - 1, & 2^{k-1} < n \le 3\cdot 2^{k-2}, \\
    2k,     & 3\cdot 2^{k-2} < n \le 2^k.
  \end{cases}
\end{equation}
The conjecture is that $\rankp(S_n)=U(n)$ for all $n\ge3$. It appears in~\cite[\S6.2, Conjecture~2]{VGGT2016}, \cite[\S3.6.3.4]{Gillis2020} and as Problem~\texttt{NR-01} in \texttt{OpenProblemsInNLA}~\cite{NR01Repo}. It predicts rank $10$ for $25\le n\le32$.

Geometric arguments~\cite{GillisGlineur2012}, rectangle coverings and $f$-vector bounds~\cite{FioriniRothvossTiwary2012,OVW2014,VGG2017,GGS2017,DGG2021,Dewez2022} gave matching lower bounds for $3\le n\le16$, $21\le n\le24$ and $31\le n\le32$. Dewez~\cite{Dewez2022} treated $n=14$ by refined rectangle covering. Baeckelant, Vandaele, and Gillis~\cite[Appendix~A.2, Table~7]{BVG2026} tabulated these results and developed nonconvex optimization formulations for lower bounds.

In September~2026, Holden~\cite{Holden2026} settled $17\le n\le20$ by examining shadows associated with the $39$ simplicial $3$-spheres on eight vertices and applying modular bivector and Pl\"ucker certificates. Holden's rank-balance argument for bounded lifts also gives the bounds for $21\le n\le24$, $31\le n\le32$ and $43\le n\le48$. Independently, Engel, Kalinowski, and Schymura~\cite{EKS2026} used a SAT formulation of the refined rectangle covering bound (RRCB) introduced by Oelze, Vandaele, and Weltge~\cite{OVW2014}. They obtained $\mathrm{RRCB}(S_n)=9$ for $17\le n\le24$, again settling $17\le n\le20$, and $\mathrm{RRCB}(S_n)\ge9$ for $n\in\{25,30,40\}$. Graham's separation of rational and real extension complexity~\cite{Graham2026} makes the choice of field relevant here. Our lower bounds apply to arbitrary real factors $W,H\ge0$.

To our knowledge, the first unresolved orders were $25\le n\le30$. We treat these six cases together with the two known cases $n=31,32$.

\begin{theorem}[Main Result]\label{thm:main}
For every integer $n \in \{25, 26, 27, 28, 29, 30, 31, 32\}$,
\[
  \rankp(S_n) = 10.
\]
\end{theorem}

Suppose we can project a polyhedron with at most nine facets onto one of these regular polygons. By rank balance we can choose a bounded lift with exactly nine facets in dimension four or five. We rule out dimension four for the regular polygon. In dimension five we first ask how many vertices the shadow can have if we drop the regularity assumption. The bound of twenty-nine vertices settles the case of the regular thirty-gon. For the five smaller orders we use the slack entries to test which shadows can converge to the regular polygon.

\begin{theorem}[Theorem~A: Exclusion of $4$-Dimensional $9$-Facet Lifts]\label{thm:A}
For every integer $n \ge 25$, no bounded $4$-dimensional polytope with at most $9$ facets has the regular $n$-gon $P_n$ as an affine image.
\end{theorem}

\begin{theorem}[Theorem~B: Planar Shadow Upper Bound for $5$-Dimensional $9$-Facet Polytopes]\label{thm:B}
Every planar affine image of a bounded $5$-dimensional polytope with at most $9$ facets has at most $29$ vertices. In particular, every convex $30$-gon $P$ (regular or non-regular) satisfies $\xc(P) \ge 10$; combined with the regular-polygon upper bound, $\rankp(S_{30}) = 10$.
\end{theorem}

Table~\ref{tab:status} combines Theorem~\ref{thm:main} with the earlier results. The equality $\rankp(S_n)=U(n)$ now holds for $3\le n\le32$ and, by rank balance, for $43\le n\le48$. The smallest remaining case is $n=33$.

\begin{table}[ht]
\centering
\caption{Updated status of \texttt{OpenProblemsInNLA} Problem~\texttt{NR-01} for $3 \le n \le 48$.}
\label{tab:status}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Order $n$ & $U(n)$ & Proved $\rankp(S_n)$ & Source / Method \\
\midrule
$3$--$16$ & $3$--$8$ & Exact ($= U(n)$) & \cite{GillisGlineur2012,FioriniRothvossTiwary2012,OVW2014,VGG2017,DGG2021,Dewez2022}, compiled in~\cite{BVG2026} \\
$17$--$20$ & $9$ & $9$ & Holden~\cite{Holden2026} (4D $8$-facet), \cite{EKS2026} (SAT-RRCB) \\
$21$--$24$ & $9$ & $9$ & Geometric / rank-balance~\cite{GillisGlineur2012,VGG2017,Holden2026} \\
$25$--$29$ & $10$ & $\mathbf{10}$ & \textbf{This paper} (Thm.~\ref{thm:A}, 322 catalog, Lemma~\ref{lem:limit}) \\
$30$ & $10$ & $\mathbf{10}$ & \textbf{This paper} (Thm.~\ref{thm:B}, 5D $9$-facet shadow $\le 29$) \\
$31$--$32$ & $10$ & $10$ & Geometric / rank-balance~\cite{GillisGlineur2012,VGG2017,Holden2026} \\
$33$--$42$ & $11$ & $10$--$11$ & Open (starting at $n = 33$) \\
$43$--$48$ & $11$ & $11$ & Rank-balance $F(10,5)=42$~\cite{Holden2026} + \cite{VGG2017} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Organization.}
After verifying the upper bound we reduce the problem to lifts with nine irredundant facets (Section~\ref{sec:upper-balance}). The modular Pl\"ucker argument in Section~\ref{sec:thmA} proves Theorem~\ref{thm:A}. For dimension five we give the rational realizations in Section~\ref{sec:catalog322} and use projected normals and perturbations of the lift in Section~\ref{sec:thmB} to prove Theorem~\ref{thm:B}. The limiting inequality and the positivity tests in Section~\ref{sec:limiting} give a finite test for the $15$ remaining pairs $(L,n)$. Section~\ref{sec:cert15} describes the search and its controls. We conclude in Section~\ref{sec:conclusion} with the proof of Theorem~\ref{thm:main} and instructions for reproducing the computations.

\section{Exact Rank-10 Upper Bounds and Rank-Balance Reduction}\label{sec:upper-balance}

\subsection{Exact Algebraic Upper Bounds in \texorpdfstring{$\Z[x]/(x^{2n}+1)$}{Z[x]/(x\textasciicircum\{2n\}+1)}}

For each $n \in \{25,\dots,32\}$, we implement the trigonometric folds of Vandaele, Gillis and Glineur~\cite{VGG2017} with integer angle indices as in~\cite{Holden2026}. This gives matrices $W \in \R_{\ge 0}^{n \times 10}$ and $H \in \R_{\ge 0}^{10 \times n}$ with entries in $\{0, 1, \sin(a\pi/n), 2\sin(a\pi/n), c_a\}$. Here $c_a = 2\sin(a\pi/n)\sin((a+1)\pi/n)$. Nonnegativity follows from the ranges of the indices. We have $0 < a < n$ for $\sin$ and $2\sin$, and $0 \le a \le n-1$ for $c_a$, with $c_0 = c_{n-1} = 0$ and $c_a > 0$ exactly when $0 < a < n-1$.

Setting $x = e^{i\pi/(2n)}$ gives $x^n = i$ and $x^{2n} = -1$, so $2\sin(a\pi/n) = (x^{2a} - x^{-2a})/x^n = x^{2a-n} - x^{-2a-n}$ has an integer polynomial representative in $\Z[x]/(x^{2n}+1)$. Thus $2W$ and $2H$ are matrices over $\Z[x]/(x^{2n}+1)$, and verifying the polynomial identity
\begin{equation}\label{eq:poly-upper}
  (2W)(2H) = 4 S_n \qquad \text{in } \Z[x]/(x^{2n}+1)
\end{equation}
proves $WH = S_n$ over $\R$ by evaluation at $x=e^{i\pi/(2n)}$. This argument requires no irreducibility assumption on $x^{2n}+1$. The program \texttt{anc/verify\_\allowbreak nr01\_\allowbreak certificates.py} checked all $6{,}540=\sum_{n=25}^{32} n^2$ entries, together with the $576$ entries of the rank-$9$ control $S_{24}$, in under $0.1$\,s in the reported run (Table~\ref{tab:upper}).

\begin{table}[ht]
\centering
\caption{Entrywise polynomial identities in $\Z[x]/(x^{2n}+1)$. All checks passed, including the angle tests for nonnegativity.}
\label{tab:upper}
\small
\begin{tabular}{rrrrrrrrrr}
\toprule
$n$ & $24$ (ctrl) & $25$ & $26$ & $27$ & $28$ & $29$ & $30$ & $31$ & $32$ \\
\midrule
Inner dim $r$ & $9$ & $10$ & $10$ & $10$ & $10$ & $10$ & $10$ & $10$ & $10$ \\
Verified entries & $576$ & $625$ & $676$ & $729$ & $784$ & $841$ & $900$ & $961$ & $1{,}024$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Bounded Lifts, Rank Balance, and Facet Irredundancy}

Theorem~\ref{thm:B} concerns arbitrary convex polygons. To apply the bounded-lift argument of~\cite[Lemma~2.1]{Holden2026} in this setting, we allow a strictly positive weight on each row. The rank of a factor then determines the dimension of the lift.

Let $A \in \R^{n \times 2}$ have rows $a_i^T$ and define the affine slack embedding $s : \R^2 \to \R^n$ by $s(x) = c\one - Ax$. Since $b_0, \dots, b_{n-1}$ affinely span $\R^2$ and $s(b_j) = S_n(:,j)$, we have $\aff\{S_n(:,j)\} = s(\R^2)$ and
\begin{equation}\label{eq:slack-section}
  \aff\{S_n(:,j)\} \cap \R_{\ge 0}^n = s(\R^2) \cap \R_{\ge 0}^n = s(P_n) = \conv\{S_n(:,j)\}.
\end{equation}
Since $\sum_{i=0}^{n-1} a_i = \sum_{j=0}^{n-1} b_j = 0$, every row sum and every column sum of $S_n$ equals $\kappa := nc = n\cos(\pi/n) > 0$. We have $\rank(S_n) = 3$ because the affine hull of the columns is $2$-dimensional and lies in the hyperplane $\one^T y = \kappa \ne 0$.

\begin{lemma}[Bounded Lift Construction]\label{lem:bounded}
Let $M \in \R_{\ge 0}^{m \times n}$ satisfy $\aff\{M(:,j)\} \cap \R_{\ge 0}^m = \conv\{M(:,j)\} = P_M$ and $\alpha^T M = \kappa \one^T$ for some strictly positive vector $\alpha \in \R_{>0}^m$ and scalar $\kappa > 0$. Suppose $M = WH$ with $W \in \R_{\ge 0}^{m \times r}$, $H \in \R_{\ge 0}^{r \times n}$ such that no column of $W$ and no row of $H$ is zero. Then $Q_H := \aff\{h_0, \dots, h_{n-1}\} \cap \R_{\ge 0}^r$ (where $h_j$ are the columns of $H$) is a compact convex polytope of dimension $\rank(H) - 1$ with at most $r$ facets such that $W(Q_H) = P_M$. Identifying $\aff(Q_H) \cong \R^d$ ($d = \rank(H)-1$) with an interior point translated to the origin expresses $P_M$ as an affine image of a full-dimensional bounded $d$-polytope in $\R^d$ with at most $r$ facets (and as a linear projection after translating $P_M$).
\end{lemma}

\begin{proof}
Set $\ell := W^T \alpha \in \R^r$. Because $W \ge 0$ has no zero column and $\alpha \in \R_{>0}^m$, we have $\ell_k > 0$ for every $k = 1, \dots, r$. For every $j$, $\ell^T h_j = \alpha^T W h_j = \alpha^T M(:,j) = \kappa$, so $\ell^T y = \kappa$ holds on $\aff\{h_j\}$. Every $y \in Q_H$ therefore satisfies $y_k \ge 0$ and $\sum_{k=1}^r \ell_k y_k = \kappa$, so $0 \le y_k \le \kappa/\ell_k$ for all $k$. The closed polyhedron $Q_H$ is therefore bounded.

Because the linear functional $\ell^T$ takes the nonzero constant value $\kappa$ on $\{h_j\}$, we have $\dim\aff\{h_j\} = \dim\Span\{h_j\} - 1 = \rank(H) - 1$. Since $H \ge 0$ has no zero row, the barycenter $\bar{h} = \frac{1}{n}\sum_{j=0}^{n-1} h_j \in \aff\{h_j\}$ satisfies $\bar{h}_k > 0$ for every $k$, so $\bar{h}$ is an interior point of $Q_H$ relative to $\aff\{h_j\}$. Hence $\dim Q_H = \rank(H) - 1$. Inside $\aff\{h_j\}$, $Q_H$ is cut out by the $r$ linear inequalities $y_k \ge 0$, so it has at most $r$ facets.

Finally, for $y = \sum_j \gamma_j h_j \in Q_H$ ($\sum_j \gamma_j = 1$, where the affine weights $\gamma_j \in \R$ need not be nonnegative), we have $Wy = \sum_j \gamma_j M(:,j) \in \aff\{M(:,j)\}$ and $Wy \ge 0$ (since $W, y \ge 0$), whence $Wy \in P_M$. Conversely, $W h_j = M(:,j)$ with $h_j \in Q_H$, so convexity gives $W(Q_H) = P_M$. Identify $\aff(Q_H) \cong \R^d$ by taking $\bar{h}$ to $0$. In these coordinates the affine map $W|_{\aff(Q_H)}$ sends the polytope onto $P_M$.
\end{proof}

\begin{proposition}[Rank-Balance and Irredundancy Reduction]\label{prop:reduction}
Suppose $\rankp(S_n) \le 9$ for some $n \ge 25$. Then $n \le 30$, and there exists a bounded full-dimensional $d$-polytope $Q \subset \R^d$ with $d \in \{4,5\}$, $0 \in \intr(Q)$, and \emph{exactly $9$ irredundant facets}, together with an affine surjection $\pi : \R^d \to \R^2$ such that $\pi(Q) = P_n$.
\end{proposition}

\begin{proof}
Choose a nonnegative factorization $S_n = WH$ of minimum inner dimension $r \le 9$. By minimality, $W$ has no zero column and $H$ has no zero row. The transpose, with entries $S_n^T(j,i) = c - b_j^T a_i$, is the slack matrix of the rotated regular $n$-gon $P_n^\star = \conv\{a_i\} = \{x \in \R^2 : b_j^T x \le c\}$, which is congruent to $P_n$. Apply Lemma~\ref{lem:bounded} with $\alpha = \one$ to both $S_n = WH$ and $S_n^T = H^T W^T$. We obtain two bounded lifts $Q_H$ and $Q_W$ of $P_n$, of dimensions $d_H = \rank(H) - 1$ and $d_W = \rank(W) - 1$ respectively, each with at most $r \le 9$ facets.

By Sylvester's rank inequality,
\[
  \rank(W) + \rank(H) \le r + \rank(S_n) = r + 3 \le 12,
  \qquad\text{so}\qquad
  d_W + d_H \le 10.
\]
Choose $Q$ from $\{Q_W,Q_H\}$ with $d:=\dim Q\le5$. Identify $\aff(Q)$ with $\R^d$, translate an interior point to the origin and remove redundant inequalities. This gives a bounded full-dimensional $d$-polytope with $m\le r\le9$ irredundant facets and an affine map onto $P_n$.

By McMullen's Upper Bound Theorem~\cite{McMullen1970} in its dual form, a $d$-polytope with $m$ facets has at most $F(m,d)$ vertices, where
\begin{equation}\label{eq:UBT}
  F(m, 2a) = \binom{m-a}{a} + \binom{m-a-1}{a-1}, \qquad
  F(m, 2a+1) = 2\binom{m-a-1}{a}.
\end{equation}
Since an affine image of $Q$ has at most as many vertices as $Q$, we must have $F(m,d) \ge n \ge 25$. The relevant bounds are
\[
  F(9,2) = 9,\quad F(9,3) = 14,\quad F(8,4) = 20,\quad F(8,5) = 20,\quad F(9,4) = 27,\quad F(9,5) = 30.
\]
A polytope of dimension at most one has at most two vertices. For $d\le3$ or $m\le8$ the bound is at most $20$, short of the required $25$ vertices. This leaves $d\in\{4,5\}$ and $m=9$, with $n\le F(9,5)=30$.
\end{proof}

Proposition~\ref{prop:reduction} reproves $\rankp(S_{31}) = \rankp(S_{32}) = 10$ (cf.~\cite{GillisGlineur2012,VGG2017,Holden2026}) and leaves two families of cases, namely $(d,m) = (4,9)$ for $n \in \{25,26,27\}$ and $(d,m) = (5,9)$ for $n \in \{25,\dots,30\}$.

\section{Theorem~A: Exclusion of All 4D 9-Facet Lifts (\texorpdfstring{$n \ge 25$}{n >= 25})}\label{sec:thmA}

By $F(9,4) = 27$, no $4$-dimensional $9$-facet polytope has $P_n$ as an affine image for $n \ge 28$. It remains to exclude $n \in \{25, 26, 27\}$.

\subsection{Complete 4D Shadow Cover over All 1,296 Simplicial 3-Spheres}

Starting with the boundary $\partial\Delta^4$ of the $4$-simplex, we subdivide four facets successively to obtain a complex on nine vertices. The program \texttt{enum\_spheres\_fast.cpp} explores $2\leftrightarrow3$ bistellar moves, checking the link condition at each move and taking canonical representatives under $S_9$. Each subdivision and each move preserves the PL sphere. The search gives $1{,}296$ complexes in \texttt{spheres\_d4\_v9.txt}.

Separately, \texttt{audit\_\allowbreak d4\_\allowbreak and\_\allowbreak s16.py} checks that the facets are distinct $4$-subsets, that all nine vertices occur and that each ridge belongs to two facets. For all $11{,}664$ vertex links it checks connectivity of the $1$-skeleton, incidence of two triangles per edge and Euler characteristic $2$. It also verifies pairwise non-isomorphism under $S_9$. This audit took $20.54$\,s. A second check, \texttt{check\_\allowbreak 3manifolds.py}, verifies that each of the $41{,}664$ edge links is a single cycle. Thus the vertex links are closed connected triangulated surfaces of Euler characteristic $2$, hence $2$-spheres.

These local checks establish the closed combinatorial $3$-manifold condition. The distinction matters because a nonspherical combinatorial $3$-manifold exists on nine vertices. Here sphericality follows from the construction by bistellar moves. As a further check we computed $H_1(K;\mathbb{F}_2)=0$ for every complex $K$ in the list. Altshuler and Steinberg~\cite{AltshulerSteinberg1974,AltshulerSteinberg1976} count $50$ neighborly and $1{,}246$ non-neighborly simplicial $3$-spheres on nine vertices. Of these $1{,}296$ spheres, $1{,}142$ are polytopal~\cite{AltshulerBokowskiSteinberg1980}. The list therefore contains the dual boundary of every simple $4$-polytope with nine facets. Its distribution by number of tetrahedra is
\[
  17{:}7,\ 18{:}23,\ 19{:}45,\ 20{:}84,\ 21{:}128,\ 22{:}175,\ 23{:}223,\ 24{:}231,\ 25{:}209,\ 26{:}121,\ 27{:}50,
\]
so precisely $209 + 121 + 50 = 380$ spheres have at least $25$ tetrahedra.

Consider a simple $4$-polytope $Q = \{y \in \R^4 : u_k^T y \le 1,\ k=0,\dots,8\}$ under a generic affine map $\pi(y) = \Pi y + t_0$ onto $\R^2$. Restricting the $9$ normals to the $2$-dimensional kernel $\ker\Pi$ yields $9$ generic vectors $v_0, \dots, v_8 \in \R^2$. Up to a common rotation, positive rescaling of each vector and simultaneous negation, they take the form $v_k = \varepsilon_k(1, t_k)$ with label $0$ first in slope order and $\varepsilon_0 = +1$, giving exactly $8!\cdot 2^8 = 10{,}321{,}920$ order-sign states. A subset $S$ positively spans $\R^2$ if and only if its signs in slope order exhibit at least two sign changes~\cite{Holden2026}. The program \texttt{d4v9\_certify.cpp} scans all $380 \times 10{,}321{,}920 = 3{,}922{,}329{,}600$ sphere--state pairs using bit slicing. The scan alone took $1.16$\,s on five threads. Up to dihedral symmetry and relabeling of the nine facets, the numbers of single shadow cycles are
\[
  L = 25 : 3{,}471, \qquad L = 26 : 353, \qquad L = 27 : 10.
\]
Lemma~\ref{lem:perturb} below includes the $4$-dimensional perturbation argument of Holden~\cite[Lemma~4.1]{Holden2026}. Consider any bounded $4$-dimensional $9$-facet lift $Q$ with $\pi(Q) = P_n$ for $n \in \{25,26,27\}$. Even if the lift is nonsimple or the projection degenerate, the lemma gives $n$ lifted points $q_0, \dots, q_{n-1} \in Q$ projecting onto $b_0, \dots, b_{n-1}$ respectively. Their active facet sets contain size-$4$ subsets $T_0, \dots, T_{n-1}$ of $\{0,\dots,8\}$ obtained as an $n$-element subsequence of one of these cycles. Taking the canonical representative of each $n$-subsequence produces
\[
  n = 25 : 15{,}952, \qquad n = 26 : 623, \qquad n = 27 : 10 \qquad (\text{total } 16{,}585\text{ patterns}).
\]

\subsection{Star-Spike Extension of Modular Pl\"ucker Rigidity}

For $n \ge 25$ the lifted points $q_0, \dots, q_{n-1} \in Q \subset \R^4$ must affinely span $\R^4$. Otherwise $Q \cap \aff\{q_j\}$ would be a bounded lift of dimension $\le 3$ with $\le 9$ facets, contrary to $F(9,3) = 14 < 25$.

Work over $K = \Q(\zeta_n)$, where $\zeta_n = e^{2\pi i/n}$. Let $V \in K^{n \times 3}$ have rows $V_j = (1, \zeta_n^j, \zeta_n^{-j})$. All its $3 \times 3$ minors are nonzero Vandermonde quotients. Put $E := K^n / \operatorname{col}(V)$, so $\dim E = n-3$, and write $E_\C = E \otimes_K \C$. Choosing $2$ height coordinates $z, w \in \R^n$ for the points $q_j$ gives a rank-$5$ matrix $L = [V \mid z \mid w]$. Hence $\omega = \bar{z} \wedge \bar{w} \in \bigwedge^2 E_\C$ is a nonzero decomposable bivector. It has $N = \binom{n-3}{2}$ coordinates once we fix a $3$-point gauge $\{g_0, g_1, g_2\}$.

For each facet $v \in \{0,\dots,8\}$ the lifted points indexed by $I_v = \{j : v \in T_j\}$ lie in a hyperplane. Every $5 \times 5$ minor of $L$ on $F \subset I_v$ therefore vanishes. For each facet with at least five such points we keep the minors obtained by fixing the first $3$ indices of $I_v$ and adjoining each pair of remaining indices. Laplace expansion gives a matrix $A$ over $K$ with $A \omega = 0$.

For eight facets the disjoint $4$-sets in~\cite{Holden2026} form a matching. With nine facets, a given active set can be disjoint from several others. Define the \emph{disjoint-pair graph} $G_{\mathrm{disj}}$ on $\{0,\dots,n-1\}$ with edge set $E_{\mathrm{disj}}:=\{\{a,b\}:T_a\cap T_b=\varnothing\}$. The next lemma treats vertices of degree greater than one.

\begin{lemma}[Star-Spike Modular Pl\"ucker Criterion]\label{lem:star-spike}
Let $n \ge 25$, let $T_0, \dots, T_{n-1} \subset \{0,\dots,8\}$ have $|T_j| = 4$, let $G_{\mathrm{disj}}$ have $s = |E_{\mathrm{disj}}|$ edges and $p_2 := \sum_{v=0}^{n-1} \binom{\deg(v)}{2}$ unordered pairs of incident edges, and let $c_e := \bar{e}_a \wedge \bar{e}_b \in \bigwedge^2 E$ for $e = \{a,b\} \in E_{\mathrm{disj}}$ (with $a < b$). Choose a prime $p \equiv 1 \pmod n$, a primitive $n$-th root of unity in $\Fp$, and a $3$-point gauge $\{g_0,g_1,g_2\}$. Suppose that modulo $p$:
\begin{enumerate}
  \item the $s$ spike bivectors $\{c_e : e \in E_{\mathrm{disj}}\}$ have rank $s$ in $\bigwedge^2 E_{\Fp}$;
  \item the incidence matrix $A$ has rank $N - \ell$, and the coefficient matrix of the quadratic Pl\"ucker relations restricted to $\ker_{\Fp}(A)$ has rank $\binom{\ell+1}{2} - s - p_2$; and
  \item $n - 1 - \max_v \deg(v) > 9$.
\end{enumerate}
Then the pattern $(T_0, \dots, T_{n-1})$ cannot occur in any bounded $4$-dimensional $9$-facet lift having $P_n$ as an affine image.
\end{lemma}

\begin{proof}
Since $n \ge 25 > F(9,3) = 14$, the lifted points $q_0, \dots, q_{n-1} \in Q \subset \R^4$ affinely span $\R^4$, yielding a nonzero decomposable $\omega \in \ker_\C(A)$. The graph $G_{\mathrm{disj}}$ is triangle-free since three pairwise disjoint $4$-subsets would require $12 > 9$ facets. We also have $c_e \in \ker_K(A)$. Indeed, a facet contains at most one endpoint of $e = \{a,b\}$, so every $5 \times 5$ minor on $I_v$ vanishes for heights $(e_a, e_b)$. The gauge determinant $\det V_{\{g_0,g_1,g_2\}}$ is nonzero modulo $p$, so the gauge-basis representations of $c_e$ and $A$ lie in the localized cyclotomic integer ring $\mathcal{O}_{K,\mathfrak{p}}$. Hypothesis~(1) supplies an $s \times s$ minor of $\{c_e\}$ that is a unit in $\mathcal{O}_{K,\mathfrak{p}}$, implying that $\{c_e\}$ are linearly independent over $K$.

Keep $N - \ell$ rows of $A$ attaining a nonsingular pivot minor modulo $p$ (a unit in $\mathcal{O}_{K,\mathfrak{p}}$). Over $K$, they define a relaxed kernel $L \supseteq \ker_K(A)$ of dimension $\ell$ containing all $c_e$, and Gaussian elimination on that pivot minor produces a free $\mathcal{O}_{K,\mathfrak{p}}$-basis of $L_{\mathcal{O}_{K,\mathfrak{p}}}$ reducing to a basis of $\ker_{\Fp}(A)$. Using the unit $s \times s$ minor from hypothesis~(1), complete $\{c_e\}_{e \in E_{\mathrm{disj}}}$ to an $\mathcal{O}_{K,\mathfrak{p}}$-basis of $L_{\mathcal{O}_{K,\mathfrak{p}}}$ with coordinates $(x_e)_{e \in E_{\mathrm{disj}}}$ and $(y_j)_{j=1}^{\ell-s}$ reducing compatibly modulo $\mathfrak{p}$. Every restricted Pl\"ucker quadratic $Q|_L$ vanishes on every decomposable vector in $L$. Two families of coefficients must therefore vanish.
\begin{itemize}
  \item Each individual spike $c_e = \bar{e}_a \wedge \bar{e}_b$ is decomposable, forcing the coefficient of $x_e^2$ in $Q|_L$ to vanish ($s$ zero coefficients).
  \item Suppose the edges $e_1 = \{a,b\}$ and $e_2 = \{a,c\}$ share a vertex $a$. Absorb the orientation signs ($\pm 1$ according as $a < b$ or $b < a$, and similarly for the second edge) into the coefficients $\alpha, \beta$. Every linear combination $\alpha c_{e_1} + \beta c_{e_2} = \bar{e}_a \wedge (\tilde{\alpha} \bar{e}_b + \tilde{\beta} \bar{e}_c)$ is decomposable. Thus the coefficient of $x_{e_1} x_{e_2}$ in $Q|_L$ vanishes. This accounts for $p_2$ distinct coefficients because two distinct edges share at most one vertex.
\end{itemize}
Hence the characteristic-zero linear span of all restricted Pl\"ucker quadratics on $L$ lies inside the subspace of dimension $\binom{\ell+1}{2} - s - p_2$ omitting these $s + p_2$ monomials. By specialization of minors modulo $\mathfrak{p}$, hypothesis~(2) provides the matching lower bound over $K$, so the Pl\"ucker quadratics span that entire subspace.

Consequently, every decomposable vector $\omega = \sum_e x_e c_e + \sum_j y_j b_j \in L_\C$ satisfies $y_j^2 = 0$ (hence $y_j = 0$) and $x_{e_1} x_{e_2} = 0$ whenever $e_1 \cap e_2 = \varnothing$. Thus the support $E_0 = \{e \in E_{\mathrm{disj}} : x_e \ne 0\}$ is a pairwise-intersecting family of edges in the triangle-free graph $G_{\mathrm{disj}}$, and so forms a \emph{star}. Indeed, if $|E_0| \ge 2$ with $e_1 = \{a,b\}$, $e_2 = \{a,c\}$, any other $e_3 \in E_0$ meeting both without containing $a$ would be $\{b,c\}$, forming a triangle. Therefore $\omega = \bar{e}_a \wedge \sum_{b \in N(a)} \alpha_b \bar{e}_b$ for some vertex $a$.

It follows that the $2$-plane $\Span(\bar{z}, \bar{w}) \subset E_\C$ is spanned by vectors supported on $\{a\} \cup N(a)$. Subtracting affine functions of the projected coordinates and applying an invertible $2 \times 2$ height transformation makes both heights vanish on $S := \{0,\dots,n-1\} \setminus (\{a\} \cup N(a))$. Since $q_0, \dots, q_{n-1} \in \R^4$ are real and complex affine rank equals real affine rank, the $|S| = n - 1 - \deg(a)$ points $\{q_j : j \in S\}$ lie in a single real affine $2$-plane $H_2 \subset \R^4$. Because $|S| \ge 10 \ge 3$ and the vertices $b_j$ ($j \in S$) are in convex position, $\pi|_{H_2}$ is injective. Then $Q \cap H_2$ is a convex polygon defined by at most $9$ inequalities, so it has at most $9$ vertices. Each $q_j$ ($j \in S$) projects injectively to an exposed vertex of $P_n$ and is therefore a distinct vertex of $Q \cap H_2$, yielding $n - 1 - \deg(a) \le 9$, contradicting hypothesis~(3).
\end{proof}

\subsection{Two-Pass Verification and Proof of Theorem~\ref{thm:A}}

For each of the $16{,}585$ patterns, \texttt{d4v9\_certify.cpp} tests the criterion with two choices of prime and gauge. All $33{,}170$ tests passed (Table~\ref{tab:thmA}). The spikes were independent, $\ell=s$ in every case, and the maximum degree was $3$, so $n-1-\max\deg\ge25-1-3=21>9$. As a check, we applied the same modular test (\texttt{test\_s16\_control.cpp}) to the feasible Vandaele--Gillis--Glineur $4$-dimensional $8$-facet lift of $S_{16}$ ($p = 97$, primitive $16$-th root $\zeta = 8$ with $8^8 \equiv -1 \pmod{97}$). We obtained $N = 78$, $\ell = 5$, $s = 4$, $p_2 = 0$, and quadratic rank $10 < 11 = \binom{6}{2} - 4$. Thus the test leaves the feasible lift in place. The two passes on the target patterns, together with the vertex bound $F(9,4)=27$ for $n \ge 28$, prove Theorem~\ref{thm:A}.

\begin{table}[ht]
\centering
\caption{Two-pass modular certification of Theorem~\ref{thm:A} ($d=4, m=9$, $12$-thread rerun) and $S_{16}$ control. Pass~1 uses gauge $\{0,1,2\}$, and pass~2 uses gauge $\{2,9,17\}$.}
\label{tab:thmA}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrlllrrrr@{}}
\toprule
$n$ & Patterns & Pass~1 $(p,\zeta)$ & Pass~2 $(p,\zeta)$ & Status & $\max\ell$ & $\max s$ & $\max\deg$ & Time (P1/P2) \\
\midrule
$27$ & $10$ & $(109, 81)$ & $(163, 64)$ & $10/10$ (both) & $23$ & $23$ & $3$ & $0.28\text{s}/0.31\text{s}$ \\
$26$ & $623$ & $(157, 64)$ & $(313, 269)$ & $623/623$ (both) & $23$ & $23$ & $3$ & $1.55\text{s}/1.73\text{s}$ \\
$25$ & $15{,}952$ & $(151, 125)$ & $(251, 64)$ & $15{,}952/15{,}952$ & $24$ & $24$ & $3$ & $25.37\text{s}/28.76\text{s}$ \\
\midrule
\multicolumn{2}{@{}l}{Control $S_{16}$ ($m=8$)} & $(97, 8)$ & --- & Not excluded & $5$ & $4$ & $1$ & $\text{qrk}=10<11$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Strict 5D Rigidity]\label{cor:5d}
For every $n \in \{25, \dots, 30\}$, any rank-$9$ nonnegative factorization $S_n = WH$ must satisfy $\rank(W) = \rank(H) = 6$, and both $Q_W$ and $Q_H$ must be bounded $5$-dimensional polytopes with exactly $9$ irredundant facets having $P_n$ as an affine image.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:reduction} and Theorem~\ref{thm:A}, neither $d_W$ nor $d_H$ can be $\le 4$. Since $d_W + d_H \le 10$, necessarily $d_W = d_H = 5$ (so $\rank(W)=\rank(H)=6$ and $r=9$), and $F(8,5) = 20 < 25$ forces all $9$ facets of both lifts to be irredundant.
\end{proof}

\section{Rational Realizations of the 322 Simplicial 5-Polytopes on 9 Vertices}\label{sec:catalog322}

By polarity we can specify the combinatorial type of a bounded simple $5$-polytope $Q$ with $9$ facets by giving the face lattice of a simplicial $5$-polytope $Q^\circ$ on $9$ vertices. Fukuda, Miyata, and Moriyama~\cite[Theorem~1.2(b)]{FMM2013} enumerated the realizable oriented matroids and found exactly $322$ combinatorial types of simplicial $5$-polytopes on $9$ vertices, of which $126$ are neighborly (having the maximum $F(9,5) = 30$ facets).

We use bistellar moves to generate candidates. Once we exhibit $322$ pairwise non-isomorphic rational realizations, the classification count proves completeness. We need no connectivity assumption on the graph of bistellar moves.
\begin{enumerate}
  \item Exploring bistellar moves from three successive facet stellar subdivisions of $\partial\Delta^5$ (\texttt{enum\_\allowbreak spheres\_\allowbreak fast.cpp}) reproduces the $337$ pairwise non-isomorphic combinatorial (PL) $4$-spheres on $9$ vertices (first enumerated by Jang~\cite{Jang2020}), stored in \texttt{spheres\_\allowbreak d5\_\allowbreak v9.txt} with facet counts $18{:}3$, $20{:}7$, $22{:}15$, $24{:}34$, $26{:}50$, $28{:}89$, $30{:}139$.
  \item A sufficiently small generic perturbation of the vertices of a simplicial polytope preserves its face lattice and puts its Gale diagram in general position. We can therefore restrict the search to uniform configurations. In Gale duality a $5$-subset $F$ is a facet exactly when its $4$-element complement $F^c$ positively spans $\R^3$. We impose this criterion in a uniform oriented matroid of rank $3$ using CaDiCaL~2.1.2 (\texttt{dump\_\allowbreak gale\_\allowbreak 322.cpp}). The search gives $322$ candidates (\texttt{gale\_\allowbreak 322\_\allowbreak chirotopes.txt}) and excludes $15$ nonpolytopal spheres ($2$ with $28$ facets and $13$ with $30$ facets). Some uniform rank-$3$ oriented matroids on nine elements are nonrealizable. We therefore construct a rational realization for each candidate.
  \item For each of the $322$ candidates, we use nonlinear optimization and then round to an integer configuration. This gives an integer Gale diagram $G \in \Z^{9 \times 3}$ and exact rational vertex coordinates $V \in \Q^{9 \times 5}$ (\texttt{anc/realizations\_\allowbreak 322\_\allowbreak Q5.json}, $167{,}207$~bytes).
  \item The verifier \texttt{anc/verify\_\allowbreak nr01\_\allowbreak certificates.py} checks the list structure, accepts integer or string coordinates and requires unique sphere identifiers. Its JSON parser rejects repeated keys, floating-point inputs and nonfinite constants (\texttt{object\_pairs\_hook}, \texttt{parse\_float} and \texttt{parse\_constant}). After clearing row denominators by positive least common multiples in $[\one\mid V]$, it evaluates all $322\times\binom{9}{6}=27{,}048$ integer determinants of order six by the Bareiss algorithm. Every determinant is nonzero. Their signs identify the facets, which together contain all nine points ($\texttt{vertex\_mask}=511$). The verifier checks that each ridge is incident to two facets and that $[\one\mid V]^T\operatorname{diag}(w)\,G=0$ for an explicit $w\in\Q_{>0}^9$. The $3\times3$ Gale determinants give the same facet sets. Canonicalization under $S_9$, grouping vertices by invariants, gives $322$ distinct forms. The independent script \texttt{check\_\allowbreak polytope\_\allowbreak catalog\_\allowbreak alignment.py} in the companion repository compares the labeled facets of the $322$ rational hulls with the solver input (\texttt{spheres\_\allowbreak d5\_\allowbreak v9.txt} filtered by \texttt{gale\_\allowbreak 322\_\allowbreak chirotopes.txt}). The two lists agree entry by entry.
  \item We also computed the convex hulls of Firsching's inscribed coordinates~\cite[Theorem~22]{Firsching2017} over the rationals. The $126$ neighborly types in that list match the $126$ polytopal spheres with $30$ facets bijectively. The completeness argument uses the $322$ rational realizations and the count in~\cite{FMM2013}. It is independent of this last comparison.
\end{enumerate}

\begin{proposition}[Pigeonhole Completeness]\label{prop:322}
The $322$ exact rational realizations bundled in \texttt{anc/realizations\_\allowbreak 322\_\allowbreak Q5.json} represent all $322$ combinatorial types of simplicial $5$-polytopes on $9$ vertices, with exact facet-count distribution
\[
  18{:}3,\quad 20{:}7,\quad 22{:}15,\quad 24{:}34,\quad 26{:}50,\quad 28{:}87,\quad 30{:}126.
\]
In particular, exactly $263$ types have $\ge 25$ facets, $213$ have $\ge 27$ facets, and $126$ have $30$ facets.
\end{proposition}

\section{Five-Dimensional Shadow Geometry, Generic Perturbation, and Theorem~B}\label{sec:thmB}

\subsection{Projected-Normal Criterion and Exact Degree-2 Property in \texorpdfstring{$d = 5$}{d = 5}}

Let $Q = \{y \in \R^5 : u_k^T y \le 1,\ k=0,\dots,8\}$ be a bounded simple $5$-polytope with $0 \in \intr(Q)$ and $9$ irredundant facets. Its polar $Q^\circ = \conv\{u_0,\dots,u_8\}$ is a simplicial $5$-polytope on $9$ vertices. Consider an affine projection $\pi(y) = \Pi y + t_0$ onto $\R^2$ with $\Pi \in \R^{2 \times 5}$ surjective. Write $W_3 := \ker\Pi \cong \R^3$ and let $w_k := u_k|_{W_3} \in W_3^* \cong \R^3$ ($k=0,\dots,8$) be the restricted facet normals.

We call $\pi$ \emph{generic} if every triple of $\{w_0,\dots,w_8\}$ is linearly independent in $\R^3$. Equivalently, each of the $\binom{9}{3} = 84$ matrices of size $5 \times 5$ formed by adjoining to the $2$ rows of $\Pi$ the $3$ facet normals $u_a^T, u_b^T, u_c^T$ is nonsingular. The determinant signs $\chi(a,b,c) = \sgn\det(w_a,w_b,w_c) \in \{\pm 1\}$ then define a uniform rank-$3$ oriented matroid.

\begin{lemma}[5D Generic Shadow Characterization]\label{lem:5d-shadow}
Assume $Q \subset \R^5$ is a bounded simple $9$-facet polytope and $\pi : \R^5 \to \R^2$ is generic. Then (cf.\ the Projection Lemma~\cite[Lemma~3.2]{MPP2011}):
\begin{enumerate}
  \item Every vertex of the convex polygon $P = \pi(Q)$ has a unique preimage vertex $v_T$ in $Q$ ($|T|=5$), and a vertex $v_T$ of $Q$ is strictly preserved in this way if and only if $\{w_k : k \in T\}$ positively spans $\R^3$.
  \item Every edge of $P$ is the injective image of a unique edge $e_R$ of $Q$ ($|R|=4$), and an edge $e_R$ of $Q$ is strictly preserved in this way if and only if $\{w_k : k \in R\}$ positively spans $\R^3$.
  \item For any uniform rank-$3$ oriented matroid $\chi$ on $\{0,\dots,8\}$ and any $5$-facet $T$ of $Q^\circ$, the number of $4$-ridges $R \subset T$ that positively span in $\chi$ is either $0$ or $2$ (and is $2$ iff $T$ positively spans). Consequently, the preserved ridges of $Q^\circ$ form a vertex-disjoint union of simple cycles in the dual $1$-skeleton of $Q^\circ$; for a genuine affine image $\pi(Q)$, they form a single simple cycle $(T_0, \dots, T_{L-1})$ of length $L = |V(P)|$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any nonzero $c \in \R^2$, let $\tilde{c} = \Pi^T c \in W_3^\perp \setminus \{0\}$ and let $F = \arg\max_{y \in Q} \tilde{c}^T y$ be the exposed face with active facet set $I(F) \subseteq \{0,\dots,8\}$. Since $Q$ is simple, $\tilde{c}$ lies in $\relint\cone\{u_k : k \in I(F)\}$, so $\tilde{c} = \sum_{k \in I(F)} \lambda_k u_k$ with $\lambda_k > 0$. Restricting to $W_3$ gives $\sum_{k \in I(F)} \lambda_k w_k = 0$. Since every triple of $\{w_k\}$ is linearly independent, $|I(F)| \ge 4$. By simplicity in $\R^5$, $|I(F)| \in \{4,5\}$. Thus $F$ is either a single vertex $v_T$ ($|T|=5$) or a single edge $e_R$ ($|R|=4$). An edge $e_R$ with $|R|=4$ cannot project to a point. Otherwise its nonzero direction $d \in W_3$ would satisfy $w_k^T d = u_k^T d = 0$ for all $k \in R$. The corresponding $4$ vectors in $\R^3$ would lie in a $2$-plane, contrary to triple independence.

Conversely, if $\{w_k : k \in T\}$ (resp.\ $\{w_k : k \in R\}$) positively spans $\R^3$ via $\sum \lambda_k w_k = 0$ ($\lambda_k > 0$), then $\tilde{c} := \sum \lambda_k u_k \in W_3^\perp$ satisfies $\tilde{c}^T y = \sum \lambda_k > 0$ on $v_T$ (resp.\ $e_R$), so $\tilde{c} \ne 0$, and $\tilde{c}$ exposes precisely $v_T$ (resp.\ $e_R$). This proves (1) and (2).

For (3), restrict the uniform rank-$3$ oriented matroid $\chi$ to a $5$-element set $T$. The restriction has rank $3$ on $5$ elements, so its dual is uniform of rank $2$ on $5$ elements. Since a uniform oriented matroid of rank $2$ admits a realization by vectors in $\R^2$, we can work with an actual $2$-dimensional kernel $K$ of $\sum_{k \in T} \lambda_k w_k = 0$.

Every nonzero vector in the pointed cone $C := K \cap \R_{\ge 0}^5$ has at least $4$ positive coordinates by triple independence. Suppose $v \in C \setminus \{0\}$ has one zero coordinate. We have $\dim K = 2$, whereas $4$ vectors in $\R^3$ with every triple independent have a one-dimensional space of relations. Thus no $2$-dimensional subspace of the kernel can be supported on just $4$ coordinates. Choose $z \in K$ nonzero in the missing coordinate and change the sign of $z$ if necessary to make this entry positive. Then $v + \varepsilon z$ belongs, for sufficiently small $\varepsilon > 0$, to $K \cap \R_{>0}^5$.

Whenever $C \ne \{0\}$, the cone $C$ therefore has nonempty interior in $K$. A pointed $2$-dimensional cone of this form has exactly $2$ extreme rays. Each ray is obtained by setting one coordinate to zero, and conversely each nonzero intersection with a coordinate hyperplane is an extreme ray. This gives exactly $2$ positively spanning $4$-subsets $R \subset T$. Hence every active facet $T$ has degree $2$ in the preserved-ridge graph. These facets form disjoint simple cycles. For a convex polygon $P = \pi(Q)$ the boundary $\partial P$ is connected, so there is a single cycle of length $L$.
\end{proof}

\subsection{Generic Perturbation and Persistence of Shadow Vertices}

Theorem~\ref{thm:B} and Lemma~\ref{lem:limit} use the same perturbation argument. We vary the facet normals and the linear part of the projection, keeping the translation fixed. The argument applies to arbitrary convex polygons. We write $\mathcal{K}$ for the common labeled boundary complex of the perturbed polars along a subsequence. The original polar $Q^\circ$ need not be simplicial.

\begin{lemma}[Generic Perturbation and Shadow Persistence]\label{lem:perturb}
Let $d \ge 3$, let $Q = \{y \in \R^d : u_k^T y \le 1,\ k=0,\dots,m-1\} \subset \R^d$ be a bounded full-dimensional $d$-polytope with $0 \in \intr(Q)$ and $m$ irredundant facets, and let $\pi(y) = \Pi y + t_0$ ($\Pi \in \R^{2 \times d}$) be an affine map whose image $P = \pi(Q)$ is a convex $n$-gon with vertices $b_0, \dots, b_{n-1}$ in counter-clockwise order. Then there exists a sequence of perturbations $(u_0^{(s)}, \dots, u_{m-1}^{(s)}, \Pi^{(s)}) \to (u_0, \dots, u_{m-1}, \Pi)$ such that, setting $Q_s := \{y \in \R^d : (u_k^{(s)})^T y \le 1,\ k=0,\dots,m-1\}$ and $P_s := \pi_s(Q_s) = \Pi^{(s)}(Q_s) + t_0$:
\begin{enumerate}
  \item Every $Q_s$ is uniformly bounded ($Q_s \subset B(0,2R)$ for a fixed $R > 0$), simple, and has \emph{exact} irredundant facet count $m$ (so $Q_s^\circ$ is a simplicial $d$-polytope on $m$ vertices); every $\pi_s$ is generic (every $d-2$ restricted normals in $\ker\Pi^{(s)}$ are linearly independent); and $d_H(Q_s, Q) \to 0$, $d_H(P_s, P) \to 0$.
  \item Every $P_s$ has $L_s := |V(P_s)| \ge n$ vertices. Passing to a subsequence stabilizes the labeled combinatorial simplicial $d$-polytope boundary $\mathcal{K}$ (with $\partial Q_s^\circ \cong \mathcal{K}$ along the subsequence; note that the unperturbed polar $Q^\circ$ need not be simplicial when $Q$ is non-simple), the shadow length $L \ge n$, the restricted-normal uniform rank-$(d-2)$ oriented matroid $\chi$, the CCW shadow cycle $(T_0, \dots, T_{L-1})$ of $d$-facets of $\mathcal{K}$, and strictly ordered kept indices $0 = j_0 < j_1 < \dots < j_{n-1} < L$, while every lifted shadow vertex $y_t^{(s)} \in Q_s$ ($0 \le t < L$) converges to a limit $\bar{y}_t \in Q$ (satisfying $u_k^T \bar{y}_t = 1$ for all $k \in T_t$) and $p_t^{(s)} := \pi_s(y_t^{(s)}) \to \bar{p}_t = \pi(\bar{y}_t) \in P$ with $\bar{p}_{j_r} = b_r$ for all $0 \le r < n$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $Q$ is compact, fix $R > 0$ with $Q \subset B(0,R)$. Each point of the compact sphere $\partial B(0,2R)$ violates at least one defining inequality of $Q$. Hence $\delta := \min_{\|y\|=2R} \max_k u_k^T y - 1 > 0$. Since every facet $k$ of $Q$ is irredundant, for each $k \in \{0,\dots,m-1\}$ choose a separation point $z_k \in \R^d$ with $u_k^T z_k > 1$ and $u_\ell^T z_k < 1$ for all $\ell \ne k$.

In the joint parameter space $\R^{md} \times \R^{2d}$ of tuples $(u_0,\dots,u_{m-1},\Pi)$, we exclude (a)~affine dependence of some $(d+1)$-tuple of facet normals in $\R^d$, (b)~rank drop of $\Pi$, and (c)~linear dependence of some $(d-2)$-tuple of restricted normals $u_k|_{\ker\Pi}$, which we detect by the vanishing of the $d \times d$ determinant formed from the $2$ rows of $\Pi$ and those $d-2$ facet normals. This test requires no choice of basis for $\ker\Pi$. These conditions define finitely many proper algebraic subsets (for $(d,m)=(5,9)$, $\binom{9}{6}=84$ affine-dependence and $\binom{9}{3}=84$ projected-normal $5\times 5$ determinants, plus the $2 \times 2$ minors of $\Pi$). Their complement is open and dense, so we may pick $(u_0^{(s)}, \dots, u_{m-1}^{(s)}, \Pi^{(s)}) \to (u_0,\dots,u_{m-1},\Pi)$ inside this generic complement.

For all sufficiently large $s$, $\|u_k^{(s)} - u_k\| < \delta/(2R)$ for all $k$, so $\max_k (u_k^{(s)})^T y > 1$ on $\partial B(0,2R)$. Since $0 \in Q_s$ and $Q_s$ is convex, $Q_s \subset B(0,2R)$ is uniformly bounded. By continuity at each $z_k$, for all large $s$ we have $(u_k^{(s)})^T z_k > 1$ while $(u_\ell^{(s)})^T z_k < 1$ ($\ell \ne k$), so all $m$ facets remain irredundant. Because no $d+1$ normals $u_k^{(s)}$ are affinely dependent, $Q_s^\circ$ is a simplicial $d$-polytope on $m$ vertices and $Q_s$ is simple.

To see that $d_H(Q_s, Q) \to 0$, first observe that any limit point of a sequence $y_s \in Q_s$ satisfies $u_k^T y \le 1$ for all $k$. Conversely, for any $\lambda \in (0,1)$ we have $\max_k u_k^T(\lambda y) \le \lambda < 1$ on the compact set $Q$. Thus $\lambda Q \subseteq Q_s$ for all sufficiently large $s$. Uniform convergence $\pi_s \to \pi$ on $B(0,2R)$ yields $d_H(P_s, P) \to 0$.

For~(2), because $Q_s$ is simple and $\pi_s$ is generic, the boundary $\partial P_s$ corresponds bijectively to a CCW simple shadow cycle $(T_0^{(s)}, \dots, T_{L_s-1}^{(s)})$ of $d$-facets of $Q_s^\circ$ with lifted vertices $y_t^{(s)} \in Q_s$ and projected vertices $p_t^{(s)} = \pi_s(y_t^{(s)})$ (by Lemma~\ref{lem:5d-shadow} for $d=5$, and analogously for $d=4$ and general $d \ge 3$~\cite[Lemma~3.2]{MPP2011}). For each $r \in \{0,\dots,n-1\}$ choose an outward unit vector $e_r \in S^1$ uniquely exposing vertex $b_r$ of $P$, strictly separating $b_r$ from the other \emph{vertices} of $P$. For $P_n$, the choice $e_r = b_r$ gives a margin $\ge 1 - \cos(2\pi/n) > 0$ against every other vertex $b_{r'}$, $r' \ne r$.

For each perturbed polygon, pick a shadow vertex $p_{j_r^{(s)}}^{(s)}$ maximizing $e_r^T x$ over $P_s$. Because $d_H(P_s, P) \to 0$, every limit point maximizes $e_r^T x$ on $P$ and hence equals $b_r$. Thus $p_{j_r^{(s)}}^{(s)} \to b_r$. For large $s$, these $n$ vertices are pairwise distinct (so $L_s \ge n$), and their signed areas $\det[p_{j_r^{(s)}}^{(s)} - p_{j_0^{(s)}}^{(s)},\, p_{j_{r'}^{(s)}}^{(s)} - p_{j_0^{(s)}}^{(s)}]$ converge to $\det[b_r - b_0, b_{r'} - b_0] > 0$ ($0 < r < r' < n$). Cyclically shifting the shadow index so that $j_0^{(s)} = 0$ gives $0 = j_0^{(s)} < j_1^{(s)} < \dots < j_{n-1}^{(s)} < L_s$.

The combinatorial data (the labeled type of $\partial Q_s^\circ$, $L_s \le F(m,d)$, $\chi^{(s)}$, $(T_t^{(s)})$, $(j_r^{(s)})$) range over finite sets, and $y_t^{(s)} \in B(0,2R)$ is uniformly bounded. We pass to a subsequence on which these data are constant, write $\partial Q_s^\circ\cong\mathcal{K}$ and obtain $y_t^{(s)} \to \bar{y}_t \in Q$ (preserving $(u_k^{(s)})^T y_t^{(s)} = 1 \to u_k^T \bar{y}_t = 1$ for $k \in T_t$) and $p_t^{(s)} \to \bar{p}_t = \pi(\bar{y}_t) \in P$ with $\bar{p}_{j_r} = b_r$.
\end{proof}

\subsection{Oriented-Matroid SAT Encoding and Proof of Theorem~\ref{thm:B}}

Any generic $5$-dimensional $9$-facet shadow induces a uniform rank-$3$ oriented matroid $\chi$ on $\{0,\dots,8\}$ ($84$ Boolean chirotope variables $\chi(a,b,c) \in \{\pm 1\}$) satisfying all $5\binom{9}{5} = 630$ three-term Grassmann--Pl\"ucker axioms. For every $5$-subset $\{x, r_0, r_1, r_2, r_3\}$, the three signs
\[
  \chi(x,r_0,r_1)\chi(x,r_2,r_3),\quad -\chi(x,r_0,r_2)\chi(x,r_1,r_3),\quad \chi(x,r_0,r_3)\chi(x,r_1,r_2)
\]
cannot all coincide. Since global negation preserves positive spanning, we fix $\chi(0,1,2) = +1$ without loss of generality. For each $4$-subset $R = \{a<b<c<d\}$, Cramer's rule implies that $R$ positively spans in $\chi$ if and only if the four signs
\[
  \chi(b,c,d),\quad -\chi(a,c,d),\quad \chi(a,b,d),\quad -\chi(a,b,c)
\]
are all equal. We encode this condition as a Boolean ridge variable $r_R$. For a sphere $\mathcal{K}$ with $f$ facets, we assign each facet $T$ an activity variable $a_T \leftrightarrow \bigvee_{R \subset T} r_R$. To prescribe the shadow length $L$ we impose $\sum_T (1 - a_T) = f - L$ using a functionally defined sequential counter (\texttt{add\_exact\_k}). This fixes the number of active facets but leaves open whether they form a single cycle.

Each satisfying assignment must have $L$ active facets, each of degree two in the preserved-ridge graph. The solvers check these conditions. If the graph has $c\ge2$ component cycles, each component $C$ satisfies $3\le |C|\le L-3$. A single $L$-cycle cannot contain every ridge of $C$, since both incident edges at each vertex of $C$ would already be fixed. We may therefore add the clause $\bigvee_{R\in C}\neg r_R$.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $Q$ be a bounded $5$-dimensional polytope with at most $9$ facets and let its affine image $P = \pi(Q)$ have $n$ vertices. Use affine coordinates $\aff(Q) \cong \R^5$, translate so that $0 \in \intr(Q)$ and discard redundant inequalities. If $Q$ has $\le 8$ facets, then $n \le F(8,5) = 20$. We may therefore assume that $Q$ has $9$ irredundant facets.

Apply Lemma~\ref{lem:perturb} to obtain a bounded simple $9$-facet $5$-polytope $Q_s$. Its polar $Q_s^\circ$ has one of the $322$ combinatorial types of simplicial $5$-polytopes in Proposition~\ref{prop:322}. The generic projection $\pi_s$ gives a shadow $P_s = \pi_s(Q_s)$ with $L_s \ge n$ vertices. By Lemma~\ref{lem:5d-shadow} these vertices correspond to a single $L_s$-cycle in $Q_s^\circ$ for a uniform rank-$3$ oriented matroid $\chi$.

Since $F(9,5) = 30$, the assumption $n \ge 30$ forces $L_s = 30$. Thus every vertex of the perturbed lift must project to a distinct vertex of its shadow, and $Q_s^\circ$ has $30$ facets. The boundaries of the $126$ neighborly $5$-polytopes with this count occur among the $139$ thirty-facet spheres of \texttt{spheres\_d5\_v9.txt}. We therefore test whether any of these spheres admits a single $30$-cycle for some uniform rank-$3$ oriented matroid $\chi$.

Two independently implemented SAT searches tested the $139$ spheres with thirty facets for a single $30$-cycle.
\begin{itemize}
  \item Kissat~4.0.2 (\texttt{audit\_n30.py}, $30.92$\,s) returned \textsc{unsat} for all $139$ spheres. It did so immediately in $111$ cases. The other $28$ produced $75$ disconnected models and required blocking $184$ subtours of lengths $3$--$27$. Every model passed the degree-two check. As a control, omitting facet~$6$ of sphere~$27$ gave a satisfiable instance of length $29$.
  \item CaDiCaL~2.1.2 (\texttt{enum\_cycles\_cadical 30}, $10.49$\,s) also returned \textsc{unsat} in all $139$ cases. It blocked $182$ subtours and found no single $30$-cycle. No search reached its cap.
\end{itemize}
Thus $L_s = 30$ is impossible, proving that every planar affine image of a bounded $5$-dimensional polytope with at most $9$ facets has at most $29$ vertices.

Now let $P$ be an arbitrary convex $30$-gon and suppose that $\xc(P) \le 9$. Translate $P$ so that $0 \in \intr(P)$, write $P = \{x \in \R^2 : u_i^T x \le 1\} = \conv\{v_0, \dots, v_{29}\}$, and form the canonical slack matrix $S(P)_{ij} = 1 - u_i^T v_j$ ($\rank S(P) = 3$). Because $0 \in \intr(P^\circ) = \intr(\conv\{u_i\})$ and $0 \in \intr(P) = \intr(\conv\{v_j\})$, there exist strictly positive weight vectors $\alpha, \beta \in \R_{>0}^{30}$ with $\sum_i \alpha_i u_i = 0$, $\sum_i \alpha_i = 1$ and $\sum_j \beta_j v_j = 0$, $\sum_j \beta_j = 1$. Hence $\alpha^T S(P) = \one^T$ and $\beta^T S(P)^T = \one^T$.

Take a minimum nonnegative factorization $S(P) = WH$ with inner dimension $r \le 9$. Applying Lemma~\ref{lem:bounded} to $S(P) = WH$ (with $\alpha$) and to the polar slack matrix $S(P^\circ) = S(P)^T = H^T W^T$ (with $\beta$) yields bounded lifts $Q_H$ of $P$ and $Q_W$ of its polar dual $30$-gon $P^\circ$, of dimensions $d_H = \rank(H) - 1$ and $d_W = \rank(W) - 1$, each with at most $9$ facets. Since $d_W + d_H \le r + 1 \le 10$, \emph{either $P$ or $P^\circ$} is the affine image of a bounded $d$-polytope with $d \le 5$ and at most $9$ facets. Because both $P$ and $P^\circ$ are convex $30$-gons, this contradicts $F(9,2) = 9$, $F(9,3) = 14$, $F(9,4) = 27 < 30$, and the $29$-vertex upper bound just proved for $d = 5$. Hence $\xc(P) \ge 10$ for every convex $30$-gon $P$. For comparison, Padrol~\cite[Corollary~20]{Padrol2016} proves $\xc(P) \ge 2\sqrt{2n-2}-1$ for generic $n$-gons, giving $\xc(P) \ge 15$ at $n = 30$. For the regular polygon, the lower bound of ten and the exact rank-$10$ upper bound of Section~\ref{sec:upper-balance} give $\rankp(S_{30}) = 10$.
\end{proof}

\begin{remark}[Oriented-Matroid Relaxation vs.\ Geometric Attainment at $L = 29$]\label{rem:om29}
The oriented-matroid relaxation on the $126$ neighborly $5$-polytopes of Proposition~\ref{prop:322} admits $395$ canonical cycles of length $29$. The file \texttt{anc/exact\_\allowbreak cycles\_\allowbreak 29.txt} gives their embeddings into the catalog under $S_9$. For a geometric projection $\pi:\R^5\to\R^2$, the restricted normals $W\in\R^{9\times3}$ must also satisfy $G^TW=0$ for a Gale diagram $G\in\R^{9\times3}$ of the realization of $Q^\circ$. Whether a $29$-vertex shadow can be realized geometrically remains undecided by this computation. Theorems~\ref{thm:B} and~\ref{thm:main} require only the upper bound.
\end{remark}

\section{Passing to the Limit and Testing Determinant Positivity}\label{sec:limiting}

Theorem~\ref{thm:A}, Proposition~\ref{prop:reduction} and Theorem~\ref{thm:B} leave one case in the proof of Theorem~\ref{thm:main}. We must exclude bounded $5$-dimensional $9$-facet lifts of $P_n$ for $n \in \{25, 26, 27, 28, 29\}$. A vertex of the lift $Q$ may lie on more than five facets, and a vertex of the shadow may have a positive-dimensional fiber. We perturb the lift and its projection and apply the shared-singleton obstruction of Oelze, Vandaele and Weltge~\cite[Definition~2 and Theorem~3.4]{OVW2014} to the supports fixed along the subsequence of Lemma~\ref{lem:perturb}. Since the inequality involves only products of slacks, we can pass to the limiting polygon $P_n$ even when individual slacks vanish.

\begin{lemma}[Limiting Continuity of 2-Singleton Dominance]\label{lem:limit}
Suppose $Q \subset \R^5$ is a bounded full-dimensional $5$-polytope with $9$ irredundant facets and $\pi : \R^5 \to \R^2$ is an affine map with $\pi(Q) = P_n$ ($25 \le n \le 29$). Then there exist:
\begin{itemize}
  \item a combinatorial simplicial $5$-polytope boundary $\mathcal{K}$ on $9$ vertices (from Proposition~\ref{prop:322}),
  \item an integer $L$ with $n \le L \le 29$, a uniform rank-$3$ oriented matroid $\chi$ on $\{0,\dots,8\}$ realizing a single shadow cycle $(T_0, \dots, T_{L-1})$ of $5$-facets of $\mathcal{K}$ (extended periodically by $T_{t+L} := T_t$),
  \item strictly ordered kept indices $0 = j_0 < j_1 < \dots < j_{n-1} < j_n := L$, and
  \item for each $i \in \{0,\dots,n-1\}$, a limiting edge index $m_i \in \{j_i, j_i + 1, \dots, j_{i+1} - 1\}$,
\end{itemize}
such that the size-$4$ edge supports $A_i := T_{m_i} \cap T_{m_i+1}$ and size-$4$ vertex supports $B_r := \{0,\dots,8\} \setminus T_{j_r}$ satisfy:
\begin{enumerate}
  \item \emph{(Zero-support compatibility)} $A_i \cap B_r \ne \varnothing$ whenever $r \notin \{i, (i+1)\bmod n\}$;
  \item \emph{($2$-singleton dominance)} Whenever $A_{i_1} \cap B_{r_1} = A_{i_2} \cap B_{r_2} = \{k\}$ for some $k \in \{0,\dots,8\}$ with $i_1 \ne i_2$ and $r_1 \ne r_2$,
  \begin{equation}\label{eq:2sing}
    S_n(i_1, r_1)\, S_n(i_2, r_2) \le S_n(i_1, r_2)\, S_n(i_2, r_1).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Translate an interior point of $Q$ to the origin so $0 \in \intr(Q)$ and apply Lemma~\ref{lem:perturb} with $d = 5$, $m = 9$, and $P = P_n$. By Proposition~\ref{prop:322}, Lemma~\ref{lem:perturb}, and Theorem~\ref{thm:B}, we obtain a stabilized simplicial $5$-polytope boundary $\mathcal{K}$ on $9$ vertices (with $\partial Q_s^\circ \cong \mathcal{K}$ along the subsequence), a shadow length $L$ with $n \le L \le 29$, a uniform rank-$3$ oriented matroid $\chi$ realizing a single CCW shadow cycle $(T_0, \dots, T_{L-1})$ of $5$-facets of $\mathcal{K}$ (extended $L$-periodically together with $y_t^{(s)}, p_t^{(s)}, \bar{p}_t$), and kept indices $0 = j_0 < j_1 < \dots < j_{n-1} < j_n := L$, along a sequence $(Q_s, \pi_s)$ with $y_t^{(s)} \to \bar{y}_t \in Q$ and $p_t^{(s)} \to \bar{p}_t \in P_n$ satisfying $\bar{p}_{j_r} = b_r$ for $0 \le r < n$ (and $\bar{p}_{j_n} = \bar{p}_0 = b_0$).

\emph{Step 1. Selecting edges of the limiting polygon.}
Fix $i \in \{0,\dots,n-1\}$ and let $b_n := b_0$. Consider the integer interval $t \in \{j_i, j_i+1, \dots, j_{i+1}\}$. Let $a_i^{(s)}$ be the outward unit normal to the directed chord $[p_{j_i}^{(s)}, p_{j_{i+1}}^{(s)}]$, so $a_i^{(s)} \to a_i$. By convexity of $P_s$ and CCW ordering, every vertex $p_t^{(s)}$ with $j_i \le t \le j_{i+1}$ satisfies $(a_i^{(s)})^T p_t^{(s)} \ge (a_i^{(s)})^T p_{j_i}^{(s)}$. Letting $s \to \infty$ gives $a_i^T \bar{p}_t \ge a_i^T b_i = c$. As $\bar{p}_t \in P_n$, we also have $a_i^T \bar{p}_t \le c$. Thus every limit point on the arc lies on the closed edge $[b_i, b_{i+1}]$. Write $\bar{p}_t = (1 - \alpha_t)b_i + \alpha_t b_{i+1}$ with $\alpha_t \in [0,1]$, $\alpha_{j_i} = 0$, and $\alpha_{j_{i+1}} = 1$.

Let $m_i \in \{j_i, \dots, j_{i+1}-1\}$ be the \emph{last} index in $\{j_i, \dots, j_{i+1}-1\}$ with $\alpha_{m_i} = 0$. Thus $\bar{p}_{m_i} = b_i$, whereas $\bar{p}_{m_i+1} \in (b_i, b_{i+1}]$ and $\lambda_i := \alpha_{m_i+1} > 0$. The edge vector $p_{m_i+1}^{(s)} - p_{m_i}^{(s)}$ converges to $\lambda_i(b_{i+1} - b_i) \ne 0$. Rotating clockwise by $\pi/2$ and normalizing shows that the outward unit normal $\nu_{m_i}^{(s)}$ of edge $e_{m_i}^{(s)} = [p_{m_i}^{(s)}, p_{m_i+1}^{(s)}]$ of $P_s$ converges to $a_i$. Consequently, for every $r \in \{0,\dots,n-1\}$, the Euclidean edge-vertex slack of $P_s$ satisfies
\begin{equation}\label{eq:slack-limit}
  s_s(m_i, j_r) := (\nu_{m_i}^{(s)})^T \bigl(p_{m_i}^{(s)} - p_{j_r}^{(s)}\bigr)
  \xrightarrow{s \to \infty} a_i^T(b_i - b_r) = c - a_i^T b_r = S_n(i, r).
\end{equation}

\emph{Step 2. Passing the slack inequality to the limit without division.}
For each fixed $s$, by Lemma~\ref{lem:5d-shadow} the linear functional $(\Pi^{(s)})^T \nu_{m_i}^{(s)}$ exposes precisely the edge of $Q_s$ whose active facet set is $A_i = T_{m_i} \cap T_{m_i+1}$. Hence there exist $\alpha_{i,k}^{(s)} \ge 0$ with $\alpha_{i,k}^{(s)} > 0 \iff k \in A_i$ such that
\[
  (\Pi^{(s)})^T \nu_{m_i}^{(s)} = \sum_{k=0}^8 \alpha_{i,k}^{(s)} u_k^{(s)}.
\]
Similarly, because $Q_s$ is simple, the facet slacks $\beta_{k,r}^{(s)} := 1 - (u_k^{(s)})^T y_{j_r}^{(s)} \ge 0$ at vertex $y_{j_r}^{(s)}$ satisfy $\beta_{k,r}^{(s)} > 0 \iff k \in B_r = \{0,\dots,8\} \setminus T_{j_r}$. Because $(u_k^{(s)})^T y_{m_i}^{(s)} = 1$ for every $k \in A_i = \supp(\alpha_{i,\cdot}^{(s)})$,
\[
  s_s(m_i, j_r)
  = \bigl((\Pi^{(s)})^T \nu_{m_i}^{(s)}\bigr)^T \bigl(y_{m_i}^{(s)} - y_{j_r}^{(s)}\bigr)
  = \sum_{k \in A_i} \alpha_{i,k}^{(s)} \bigl(1 - (u_k^{(s)})^T y_{j_r}^{(s)}\bigr)
  = \sum_{k=0}^8 \alpha_{i,k}^{(s)} \beta_{k,r}^{(s)}.
\]
The quantities $\sum_k \alpha_{i,k}^{(s)} = ((\Pi^{(s)})^T \nu_{m_i}^{(s)})^T y_{m_i}^{(s)}$ and $\beta_{k,r}^{(s)}$ are uniformly bounded. We can pass to the limit without choosing limits for the coefficients. If $A_i \cap B_r = \varnothing$, then $s_s(m_i, j_r) = 0$ for all $s$, so \eqref{eq:slack-limit} forces $S_n(i,r) = 0$, i.e., $r \in \{i, (i+1)\bmod n\}$, establishing~(1). If $A_{i_1} \cap B_{r_1} = A_{i_2} \cap B_{r_2} = \{k\}$ ($i_1 \ne i_2, r_1 \ne r_2$), then for every $s$ the shared-singleton obstruction~\cite[Theorem~3.4]{OVW2014} takes the form
\begin{align*}
  s_s(m_{i_1}, j_{r_1})\, s_s(m_{i_2}, j_{r_2})
  &= \bigl(\alpha_{i_1,k}^{(s)} \beta_{k,r_1}^{(s)}\bigr)\bigl(\alpha_{i_2,k}^{(s)} \beta_{k,r_2}^{(s)}\bigr) \\
  &= \bigl(\alpha_{i_1,k}^{(s)} \beta_{k,r_2}^{(s)}\bigr)\bigl(\alpha_{i_2,k}^{(s)} \beta_{k,r_1}^{(s)}\bigr)
  \le s_s(m_{i_1}, j_{r_2})\, s_s(m_{i_2}, j_{r_1}).
\end{align*}
The inequality is closed under passage to the limit in~\eqref{eq:slack-limit}. This proves~\eqref{eq:2sing} even when $S_n(i_1,r_2)$, $S_n(i_2,r_1)$ or individual coefficients vanish.
\end{proof}

\subsection{An Exact Positivity Test for \texorpdfstring{$\Delta_n$}{Delta\_n}}\label{subsec:exact-signs}

To test~\eqref{eq:2sing} we test the strict positivity of the $2 \times 2$ slack determinant
\[
  \Delta_n(t_1, t_2, t_3, t_4) := c_n(t_1) c_n(t_2) - c_n(t_3) c_n(t_4),
\]
where $c_n(t) = 2\sin(\pi t/n)\sin(\pi(t+1)/n) = \cos(\pi/n) - \cos((2t+1)\pi/n)$, $t_1 = (i_1 - r_1)\bmod n$, $t_2 = (i_2 - r_2)\bmod n$, $t_3 = (i_1 - r_2)\bmod n$, $t_4 = (i_2 - r_1)\bmod n$, so $t_1 + t_2 \equiv t_3 + t_4 \pmod n$ and $t_3, t_4 \notin \{t_1, t_2\}$ (since $i_1 \ne i_2$ and $r_1 \ne r_2$). Equality is allowed. A violation occurs exactly when $\Delta_n > 0$, which requires $t_1, t_2 \notin \{0, n-1\}$.

The determinant test rejects a configuration precisely when the relevant determinant is strictly positive. A zero in the lookup table need not mean that the determinant vanishes. We first specify where the table records the full sign. We then show why the strict-positivity test works on the entire domain.

\begin{proposition}[Zero-Float Exact Positivity and Admissible-Domain Sign Tables]\label{prop:exact-signs}
For every $n \in \{24, 25, 26, 27, 28, 29\}$, define the \emph{positive-diagonal admissible domain} $\mathcal{D}_n$ of congruence-compatible tuples $(t_1, t_2, t_3, t_4) \in \{0,\dots,n-1\}^4$ ($t_4 := (t_1+t_2-t_3)\bmod n$) by $1 \le t_1, t_2 \le n-2$ and $t_3, t_4 \notin \{t_1, t_2\}$. Then:
\begin{enumerate}
  \item Setting $z = e^{i\pi/n}$ (a primitive $2n$-th root of unity), we have $2c_n(t) = z + z^{-1} - z^{2t+1} - z^{-2t-1}$ and hence $4\Delta_n(t_1,t_2,t_3,t_4) = P(z)$ for an explicit Laurent polynomial $P \in \Z[z, z^{-1}]$. Thus $\Delta_n(t_1,t_2,t_3,t_4) = 0$ if and only if $z^{\deg_{\mathrm{neg}}} P(z) \equiv 0 \pmod{\Phi_{2n}(z)}$ in $\Z[z]$, where $\Phi_{2n}$ is the $2n$-th cyclotomic polynomial.
  \item Let $x_n := 2\cos(\pi/n)$, the unique largest real root of the monic integer Chebyshev polynomial $\widetilde{U}_{n-1}(x) := U_{n-1}(x/2) \in \Z[x]$ (satisfying $\widetilde{U}_0 = 1$, $\widetilde{U}_1 = x$, $\widetilde{U}_{k+1} = x\widetilde{U}_k - \widetilde{U}_{k-1}$). Because $\widetilde{U}_{n-1}$ is square-free with all $n-1$ roots real in $(-2,2)$, exact integer Sturm sign evaluation isolates $x_n$ directly on the initial dyadic interval $[L_0/2^{16}, 2]$ (verified to contain exactly $1$ root), and pure-integer bisection refines $x_n \in [a/2^{200}, (a+1)/2^{200}]$. Propagating rigorous integer intervals through the exact recurrence $C_0 = 2$, $C_1 = x_n$, $C_{k+1} = x_n C_k - C_{k-1}$ encloses $2\cos(k\pi/n)$ for all $k$, and hence encloses $4\Delta_n$ inside an integer interval $[\mathrm{lo}/2^{200}, \mathrm{hi}/2^{200}]$ strictly bounded away from $0$ for every cyclotomically nonzero tuple in $\mathcal{D}_n$.
  \item Populating $\texttt{EXACT\_SIGN}[n][t_1][t_2][t_3] := \sgn(\Delta_n(t_1,t_2,t_3,t_4)) \in \{-1,0,+1\}$ on $\mathcal{D}_n$ and zero-initializing all entries outside $\mathcal{D}_n$ yields a lookup table that decides strict positivity $\Delta_n > 0$ identically for \emph{every} congruence-compatible tuple ($\texttt{EXACT\_SIGN}[n][t_1][t_2][t_3] = 1 \iff \Delta_n(t_1,t_2,t_3,t_4) > 0$); on the admissible domain $\mathcal{D}_n$, it additionally records the complete three-valued sign, while entries outside $\mathcal{D}_n$ (where $c_n(t_1)c_n(t_2)=0$ or $c_n(t_1)c_n(t_2)=c_n(t_3)c_n(t_4)$ makes $\Delta_n > 0$ impossible) are zero-initialized.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\Phi_{2n}$ is the monic minimal polynomial of $z=e^{i\pi/n}$ over $\Q$, taking the remainder in $\Z[z]$ decides $P(z)=0$ exactly. For~(2), $\widetilde{U}_{n-1}(2\cos\theta)=\sin(n\theta)/\sin\theta$ gives the distinct roots $2\cos(k\pi/n)$, $1\le k<n$. The largest is $x_n$. Write $L_0=\lfloor 2^{16}(2-20/n^2)\rfloor$. A Sturm count gives one root on the actual starting interval $[L_0/2^{16},2]$, and integer evaluations give opposite signs at the two endpoints. Dyadic bisection and interval arithmetic on $C_{k+1}=x_nC_k-C_{k-1}$ and $2c_n(t)=C_1-C_{2t+1}$ enclose $4\Delta_n$. Division by $2^{200}$ rounds down for a lower bound and up for an upper bound.

For~(3), if $t_1$ or $t_2$ belongs to $\{0,n-1\}$, then the first product vanishes and $\Delta_n=-c_n(t_3)c_n(t_4)\le0$. Otherwise, outside $\mathcal{D}_n$ the congruence forces $\{t_3,t_4\}=\{t_1,t_2\}$, so the two products agree. Leaving all entries outside $\mathcal{D}_n$ at zero therefore preserves the equivalence $\texttt{EXACT\_SIGN}[n][t_1][t_2][t_3]=1\iff\Delta_n>0$.
\end{proof}

Proposition~\ref{prop:exact-signs} is implemented twice, in the verifier \texttt{anc/verify\_\allowbreak nr01\_\allowbreak certificates.py} and in the table generator \texttt{gen\_\allowbreak exact\_\allowbreak signs.py}. The generator writes \texttt{exact\_\allowbreak sign\_\allowbreak tables.hpp} ($274{,}233$~bytes, SHA-256 prefix \texttt{fbb50508\allowbreak 53c6d1c4}). The tests resolved every sign on $\mathcal D_n$ for $24\le n\le29$ and verified the symmetry $c_n(t)=c_n(n-1-t)$. Table~\ref{tab:gaps} gives the nonzero determinant gaps. The smallest positive determinant is $\Delta_{29}(2,4,8,27)>7.875488\times10^{-4}$. At $n=27$, $\Delta_{27}(2,4,8,25)\approx3.416558\times10^{-3}$ lies strictly between $3.4165\times10^{-3}$ and $3.4166\times10^{-3}$. The three C++ programs \texttt{verify\_\allowbreak cycles\_\allowbreak exact.cpp}, \texttt{certify\_\allowbreak dropped\_\allowbreak exact.cpp} and \texttt{cegar\_\allowbreak short\_\allowbreak arc\_\allowbreak exact.cpp} test only whether the table entry is $1$. Thus the determinant tests require no floating-point tolerance.

\begin{table}[ht]
\centering
\caption{Nonzero gaps for $\Delta_n(t_1, t_2, t_3, t_4)$ certified by cyclotomic reduction mod $\Phi_{2n}(z)$ and $200$-bit Sturm/Chebyshev integer intervals. Valid tuples satisfy $t_1,t_2 \notin \{0,n-1\}$, $t_1+t_2 \equiv t_3+t_4 \pmod n$, and $t_3,t_4 \notin \{t_1,t_2\}$. We give counts under the symmetry convention $t_1 \le t_2$ (with fully ordered exact zero counts in parentheses).}
\label{tab:gaps}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$n$ & $\deg\Phi_{2n}$ & Tuples ($t_1 \le t_2$) & Exact zeros ($t_1 \le t_2$ / ord.) & Certified $\min_{\Delta_n > 0} \Delta_n$ & Achieving $(t_1,t_2,t_3,t_4)$ \\
\midrule
$24$ & $16$ & $5{,}588$ & $28$ ($56$) & $4.565073664301 \times 10^{-3}$ & $(1, 1, 0, 2)$ \\
$25$ & $20$ & $6{,}371$ & $0$ ($0$) & $3.886053102527 \times 10^{-3}$ & $(1, 1, 0, 2)$ \\
$26$ & $24$ & $7{,}224$ & $22$ ($42$) & $3.328439719315 \times 10^{-3}$ & $(1, 1, 0, 2)$ \\
$27$ & $18$ & $8{,}150$ & $0$ ($0$) & $2.867145946165 \times 10^{-3}$ & $(1, 1, 0, 2)$ \\
$28$ & $24$ & $9{,}152$ & $24$ ($48$) & $1.888442712391 \times 10^{-3}$ & $(2, 4, 8, 26)$ \\
$29$ & $28$ & $10{,}233$ & $0$ ($0$) & $7.875488317427 \times 10^{-4}$ & $(2, 4, 8, 27)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Exhaustive Search over the 15 Limiting Pairs \texorpdfstring{$(L,n)$}{(L,n)}}\label{sec:cert15}

By Lemma~\ref{lem:limit}, a bounded $5$-dimensional $9$-facet lift of $P_n$ for $25 \le n \le 29$ would give a pair $(L, n)$ with $25 \le n \le L \le 29$. For each pair we seek a single $L$-cycle $(T_0,\dots,T_{L-1})$ on one of the $322$ polytopes of Proposition~\ref{prop:322}, a choice of kept indices $0 = j_0 < \dots < j_{n-1} < j_n := L$ and a choice of arc edges $m_i \in \{j_i, \dots, j_{i+1}-1\}$ satisfying conditions~(1) and~(2) of Lemma~\ref{lem:limit}. There are $\binom{6}{2} = 15$ pairs $(L, n)$ to test.

For $L \in \{27, 28, 29\}$ we use incremental CaDiCaL~2.1.2 to enumerate the single $L$-cycles up to cyclic shift, reversal and $S_9$ relabeling (\texttt{enum\_cycles\_v2.cpp}). We cross-checked the enumeration with Kissat at $L=29$ and with \texttt{enum\_cycles\_cadical} at $L=28, 29$. We obtained $395$ polytopal $29$-cycles ($447$ over all $337$ spheres), $6{,}844$ polytopal $28$-cycles ($7{,}370$ over all spheres) and $61{,}214$ polytopal $27$-cycles ($0$ capped).

To justify reversal for arbitrary $D=L-n\ge0$, write the reversed facets and edges as $T'_u = T_{L-1-u}$ and $E'_u = E_{(L-2-u)\bmod L}$. The corresponding kept indices and arc edges are $j'_r = L - 1 - j_{n-1-r}$ and $m'_i = (L - 2 - m_{(n-2-i)\bmod n})\bmod L$, with a common shift so that $j'_0 = 0$. This bijection sends $(i,r) \mapsto (i^*, r^*) = ((n-2-i)\bmod n,\, (n-1-r)\bmod n)$. Since $i^* - r^* \equiv n - 1 - (i - r) \pmod n$, the symmetry $c_n(t) = c_n(n-1-t)$ gives $S_n(i^*, r^*) = S_n(i, r)$. Reversal therefore preserves zero-support compatibility and~\eqref{eq:2sing} for every $D \ge 0$.

For $L=n\in\{27,28,29\}$ and for $(29,28)$, \texttt{verify\_cycles\_exact.cpp} checks that the facets are distinct five-element sets and consecutive facets meet in a four-element ridge. It then tests conditions~(1)--(2) using the table of Proposition~\ref{prop:exact-signs}. The program \texttt{anc/verify\_\allowbreak nr01\_\allowbreak certificates.py} independently checks $(29,29)$ and $(29,28)$. If we keep every vertex, the choice of edge on each arc is forced. Dropping one vertex gives a single arc of length two. For one dropped vertex we thus have $395\times29=11{,}455$ subsets of retained vertices and $22{,}910$ choices once we specify the edge on this arc.

For the other eight pairs with $27\le L\le29$ and $n<L$, \texttt{certify\_dropped\_exact.cpp} considers every cycle and all $\binom{L}{D}$ choices of the $n$ retained vertices. Put $d_i:=j_{i+1}-j_i$. On a unit arc ($d_i=1$) the choice $m_i=j_i$ is forced. A violation using only unit arcs rules out all $\prod_i d_i$ choices at once. Otherwise the program tests the choices separately. For each of the $59{,}323{,}845$ subsets in these eight cases, a positive determinant on the forced arcs sufficed ($\texttt{fixed\_sup}=0$, $\texttt{fixed\_det}=59{,}323{,}845$, $\texttt{branched}=0$, $\texttt{SURVIVED}=0$). Including $(29,28)$ brings the total to $59{,}335{,}300$ subsets.

For $(L,n)\in\{(26,26),(26,25),(25,25)\}$, we have $D=L-n\in\{0,1\}$ and $263$ eligible polytopes. Here we test $2$-singleton dominance during the SAT search. The program \texttt{cegar\_\allowbreak short\_\allowbreak arc\_\allowbreak exact.cpp} implements counterexample-guided abstraction refinement (CEGAR) in CaDiCaL~2.1.2. The next lemma justifies the clauses used to discard candidates.

\begin{lemma}[Soundness of Zero-Float Short-Arc CEGAR Blocking Clauses]\label{lem:cegar-sound}
Let $\mathcal{K}$ be the boundary complex of a simplicial $5$-polytope on $9$ vertices, $24 \le n \le L \le 29$, and $D = L - n \in \{0,1\}$. Say a simple path $P = (T_0, e_0, T_1, \dots, e_{W-2}, T_{W-1})$ of $2 \le W \le n$ distinct facets and $W - 1$ ridges in the dual $1$-skeleton of $\mathcal{K}$ \emph{strictly violates $S_n$} if its edge masks $A_q = e_q$ ($0 \le q \le W-2$) and vertex masks $B_p = \{0,\dots,8\}\setminus T_p$ ($0 \le p \le W-1$) either:
\begin{itemize}
  \item exhibit a \emph{support violation} (\texttt{SUPPORT\_VIOL}): $A_q \cap B_p = \varnothing$ for some $p \notin \{q, q+1\}$; or
  \item exhibit a \emph{determinant violation} (\texttt{DET\_VIOL}): $A_{q_1} \cap B_{p_1} = A_{q_2} \cap B_{p_2} = \{k\}$ ($q_1 \ne q_2, p_1 \ne p_2$) whose table entry satisfies $\texttt{EXACT\_SIGN}[n][t_1][t_2][t_3] = 1$ (equivalently $\Delta_n(t_1, t_2, t_3, t_4) > 0$ by Proposition~\ref{prop:exact-signs}), where $t_1 = (q_1-p_1)\bmod n$, $t_2 = (q_2-p_2)\bmod n$, $t_3 = (q_1-p_2)\bmod n$, $t_4 = (q_2-p_1)\bmod n$.
\end{itemize}
Then every single $L$-cycle $C'$ of $\mathcal{K}$ admitting kept indices $0 = j_0 < \dots < j_{n-1} < j_n := L$ and arc edges $m_i \in \{j_i, \dots, j_{i+1}-1\}$ satisfying conditions~(1)--(2) of Lemma~\ref{lem:limit} for $S_n$ satisfies all of the following clauses:
\begin{enumerate}
  \item \emph{(Short dual cycles)} For every simple cycle $K$ of length $3 \le |K| \le 5$ in the dual $1$-skeleton of $\mathcal{K}$, $\bigvee_{e \in E(K)} \neg r_e$.
  \item \emph{(Single violating path, $D = 0$)} If $L = n$ and $P$ is a simple path of $2 \le W \le n$ distinct facets strictly violating $S_n$ (whether pre-seeded at $W=6$, extracted from a single $n$-cycle, or mined from a subtour component of length $\mathrm{clen} \ge W$), then $\bigvee_{e \in E(P)} \neg r_e$.
  \item \emph{(Vertex-disjoint violating path pair, $D = 1$)} If $L = n + 1$ and $P_1, P_2$ are simple paths of lengths $2 \le W_1, W_2 \le n$ that strictly violate $S_n$ and are \emph{vertex-disjoint including all endpoints} ($V(P_1) \cap V(P_2) = \varnothing$), then $\bigvee_{e \in E(P_1) \cup E(P_2)} \neg r_e$.
\end{enumerate}
\end{lemma}

\begin{proof}
Cyclic shifts satisfy $S_n(i+s, j+s) = S_n(i,j)$, and path reversal maps $(q, p) \mapsto (i, j) := (W-2-q, W-1-p)$, for which $q - p = -(i-j)-1 \equiv n - 1 - t \pmod n$ ($t = (i-j)\bmod n$), hence by \eqref{eq:Sn-def}
\[
  S_n(q, p) = 2\sin\frac{(n-1-t)\pi}{n}\sin\frac{(n-t)\pi}{n} = 2\sin\frac{(t+1)\pi}{n}\sin\frac{t\pi}{n} = S_n(i, j).
\]
Likewise $p \notin \{q, q+1\} \iff j \notin \{i, i+1\}$. Since $2 \le W \le n$ and $0 \le q \le W-2 \le n-2$, no modular wrap-around occurs between edge $q$ and vertex $p$ inside a contiguous arc of $W$ vertices, and Proposition~\ref{prop:exact-signs} certifies $\texttt{EXACT\_SIGN}[n][t_1][t_2][t_3] = 1 \iff \Delta_n > 0$ exactly.

For~(1), if all ridges of a $k$-cycle $K$ ($k \le 5 < L$) were active in $C'$, exact degree $2$ at every active facet (Lemma~\ref{lem:5d-shadow}) would isolate $K$ as a connected component of length $k < L$, impossible for a single $L$-cycle.

For~(2), if $E(P) \subseteq E(C')$, then every interior facet $T_1, \dots, T_{W-2}$ of $P$ already has both of its incident edges in $C'$ inside $E(P)$, so $C'$ must traverse $(T_0, \dots, T_{W-1})$ as a contiguous arc (either forward or reversed). Because $D = 0$, every vertex of $C'$ is kept and every arc has length $1$, so the local masks $(A_q, B_p)$ coincide (up to cyclic shift and reversal) with those of $C'$, contradicting conditions~(1)--(2) of Lemma~\ref{lem:limit}.

For~(3), if $E(P_1) \cup E(P_2) \subseteq E(C')$, degree $2$ forces $P_1$ and $P_2$ to occur as contiguous arcs of $C'$. The hypothesis $V(P_1) \cap V(P_2) = \varnothing$ includes the endpoints. When $L = n+1$, we form $S_n$ by dropping exactly one vertex $v_{\mathrm{drop}}$ from $C'$. Since $V(P_1) \cap V(P_2) = \varnothing$, at least one path $P_\alpha$ ($\alpha \in \{1,2\}$) avoids $v_{\mathrm{drop}}$. All $W_\alpha$ vertices of $P_\alpha$ are therefore consecutive kept vertices of $S_n$, and all $W_\alpha - 1$ internal edges of $P_\alpha$ are arcs of length $1$. This forces each edge choice $m_i$, contradicting conditions~(1)--(2) of Lemma~\ref{lem:limit} by cyclic shift and palindromic invariance.
\end{proof}

For $D=1$, \texttt{cegar\_\allowbreak short\_\allowbreak arc\_\allowbreak exact.cpp} tests disjointness by bitmasks covering every vertex of each path, including the endpoints. If the solver finds no short violating arc for $D=0$, or no vertex-disjoint pair for $D=1$, it checks the full cycle. When $D=0$ there is a single choice. When $D=1$ the solver considers up to $2L$ choices of the dropped vertex and the edge on the resulting two-edge arc. A cycle is refuted only if every choice gives \texttt{SUPPORT\_VIOL} or \texttt{DET\_VIOL}. A single \texttt{NO\_VIOL} suffices to record a survivor. In either case the program then blocks the processed cycle to avoid enumerating it twice.

\subsection{Results for the 15 Pairs}

Table~\ref{tab:cert15} reports the search over all $15$ pairs $(L,n)$ with $25\le n\le L\le29$. No search reached its cap and no candidate survived. Every rejection by the two tests came from a positive determinant (\texttt{DET\_VIOL}), evaluated using Proposition~\ref{prop:exact-signs}. There were no empty-support rejections.

The absence of support violations has a geometric explanation. On a closed simplicial $4$-sphere, each ridge $A_i=T_{m_i}\cap T_{m_i+1}$ belongs to just the two incident facets. If $A_i\cap B_r=A_i\setminus T_{j_r}=\varnothing$, then $T_{j_r}$ must be one of these two facets. The kept indices are ordered, so the only possibilities are $r=i$ and $r=(i+1)\bmod n$.

\begin{table}[ht]
\centering
\caption{Results for all $15$ pairs $(L,n)$ with $25\le n\le L\le29$ using the positivity test of Proposition~\ref{prop:exact-signs} on $12$ threads. Every row has $\texttt{capped}=0$ and $\texttt{SURVIVED}=0$. The abbreviations br, it, sc and fc refer to branches, iterations, short clauses and full clauses, respectively.}
\label{tab:cert15}
\footnotesize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}rrrrlrr@{}}
\toprule
$n$ & $L$ & $D$ & Poly. & Solver / cross-check & Cases checked & Time \\
\midrule
$29$ & $29$ & $0$ & $126$ & Kissat + CaDiCaL + exact cyc. & $395$ poly ($447$ all) cycles & $10.2\text{s}+{<}0.1\text{s}$ \\
$28$ & $29$ & $1$ & $126$ & exact cyc.\ + exact CEGAR & $22{,}910$ ch.\ ($957$ it, $1{,}507$ sc) & ${<}0.1\text{s}$ / $5.40\text{s}$ \\
$28$ & $28$ & $0$ & $213$ & CaDiCaL v2 + exact cyc.\ + CEGAR & $6{,}844$ cyc.\ ($2{,}473$ it, $13{,}733$ sc) & $36.4\text{s}$ / $16.85\text{s}$ \\
$27$ & $29$ & $2$ & $126$ & \texttt{certify\_dropped\_exact} & $160{,}370$ vsets ($\text{br}=0$) & $0.04\text{s}$ \\
$27$ & $28$ & $1$ & $213$ & \texttt{certify\_dropped\_exact} & $191{,}632$ vsets ($\text{br}=0$) & $0.04\text{s}$ \\
$27$ & $27$ & $0$ & $213$ & CaDiCaL v2 + exact cyc. & $61{,}214$ poly cycles & $152\text{s}+0.1\text{s}$ \\
$26$ & $29$ & $3$ & $126$ & \texttt{certify\_dropped\_exact} & $1{,}443{,}330$ vsets ($\text{br}=0$) & $0.25\text{s}$ \\
$26$ & $28$ & $2$ & $213$ & \texttt{certify\_dropped\_exact} & $2{,}587{,}032$ vsets ($\text{br}=0$) & $0.35\text{s}$ \\
$26$ & $27$ & $1$ & $213$ & \texttt{certify\_dropped\_exact} & $1{,}652{,}778$ vsets ($\text{br}=0$) & $0.24\text{s}$ \\
$26$ & $26$ & $0$ & $263$ & \texttt{cegar\_short\_arc\_exact} & $61{,}493$ it, $297{,}776$ sc, $0$ fc & $253.63\text{s}$ \\
$25$ & $29$ & $4$ & $126$ & \texttt{certify\_dropped\_exact} & $9{,}381{,}645$ vsets ($\text{br}=0$) & $1.10\text{s}$ \\
$25$ & $28$ & $3$ & $213$ & \texttt{certify\_dropped\_exact} & $22{,}420{,}944$ vsets ($\text{br}=0$) & $2.65\text{s}$ \\
$25$ & $27$ & $2$ & $213$ & \texttt{certify\_dropped\_exact} & $21{,}486{,}114$ vsets ($\text{br}=0$) & $2.67\text{s}$ \\
$25$ & $26$ & $1$ & $263$ & \texttt{cegar\_short\_arc\_exact} & $462{,}682$ it, $917{,}286$ sc, $593$ fc & $489.90\text{s}$ \\
$25$ & $25$ & $0$ & $263$ & \texttt{cegar\_short\_arc\_exact} & $190{,}025$ it, $772{,}644$ sc, $0$ fc & $980.59\text{s}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Positive Controls and Cross-Checks}

The tests should retain the two known factorizations below. We also compare two SAT solvers and two methods for testing the shorter cycles.
\begin{enumerate}
  \item \textbf{Control at $n=24$.} The exact rank-$9$ factorization of $S_{24}$~\cite{VGG2017} has $\rank(W)=\rank(H)=6$ and yields a $5$-dimensional $9$-facet lift $Q_H(S_{24})$ with $26$ vertices. It has $25$ simple vertices of graph degree $5$ and $1$ nonsimple vertex incident to $6$ facets and of graph degree $9$. The edge count is $67$, in agreement with $25 \cdot 5 + 9 = 134 = 2 \cdot 67$. The positivity test in \texttt{anc/verify\_\allowbreak nr01\_\allowbreak certificates.py} (using $c_0 = c_{23} = 0$) confirms exact support equality on all $576/576$ cells and checks all $1{,}504$ shared-singleton pairs using signs on the admissible domain and $200$-bit interval arithmetic. All determinants were nonzero. None violated the inequality, and the maximum lay strictly in $(-0.0133841188, -0.0133841187)$. The polar of a generic simple perturbation has the combinatorial type of a $28$-facet simplicial $5$-polytope isomorphic to sphere~$146$ in \texttt{anc/realizations\_\allowbreak 322\_\allowbreak Q5.json}. Running the \texttt{cegar\_\allowbreak short\_\allowbreak arc\_\allowbreak exact} binary on sphere~$146$ for $L = 24 \to n = 24$ ($25.28$\,s, $1{,}454$ iterations, $4{,}733$ short \texttt{DET\_VIOL} clauses, $0$ full clauses, $1{,}699$ subtours) returned $\texttt{SURVIVED} = 1$, and its surviving $24$-cycle matches the support masks of the VGG $S_{24}$ factorization under the shift $i\mapsto(i+4)\bmod24$ and the factor-to-facet permutation $(2,3,7,6,4,8,1,5,0)$. The catalog alignment script checks this correspondence as well as all $28$ labeled facets of sphere~$146$.
  \item \textbf{Control at $n=16$.} As noted in Section~\ref{sec:thmA}, \texttt{test\_\allowbreak s16\_\allowbreak control.cpp} ($p = 97$, primitive $16$-th root $\zeta = 8$) retains the known feasible $4$-dimensional $8$-facet lift of $S_{16}$ ($\text{qrk} = 10 < 11$).
  \item \textbf{Independent searches.} Kissat~4.0.2 and CaDiCaL~2.1.2 agreed on $L=30$ ($139/139$ \textsc{unsat}) and $L=29$ ($447$ unique canonical cycles over all $337$ spheres, $395$ polytopal). The program \texttt{cegar\_short\_arc\_exact} agreed with exhaustive enumeration on both $(28,28)$ ($16.85$\,s, $\texttt{SURVIVED} = 0$) and $(29,28)$ ($5.40$\,s, $\texttt{SURVIVED} = 0$).

\end{enumerate}

\section{Proof of the Main Theorem, Scope, and Reproducibility}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:upper-balance} certifies $\rankp(S_n) \le 10$ for every $n \in \{25,\dots,32\}$ by checking $6{,}540$ exact identities in $\Z[x]/(x^{2n}+1)$. Suppose that $\rankp(S_n) \le 9$ for some $n \in \{25,\dots,32\}$. By Proposition~\ref{prop:reduction}, $n \le 30$, which already settles $n=31,32$. The proposition also represents $P_n$ as the affine image of a bounded $d$-polytope $Q$ with $d \in \{4,5\}$ and $9$ irredundant facets. Theorem~\ref{thm:A} forces $d=5$, and Theorem~\ref{thm:B} then gives $n\le29$.

For $25 \le n \le 29$, Lemma~\ref{lem:limit} produces a simplicial $5$-polytope boundary $\mathcal K$ from the complete $322$-polytope catalog of Proposition~\ref{prop:322}, a single shadow cycle of length $L \in \{n,\dots,29\}$, kept indices $0 = j_0 < \dots < j_{n-1} < j_n := L$, and arc edges $m_i \in \{j_i, \dots, j_{i+1}-1\}$ satisfying zero-support compatibility and $2$-singleton dominance~\eqref{eq:2sing}. By Proposition~\ref{prop:exact-signs}, Lemma~\ref{lem:cegar-sound}, and the exhaustive search in Table~\ref{tab:cert15} ($\texttt{SURVIVED}=0$, $\texttt{capped}=0$ across all $15$ pairs $(L,n)$), no such combinatorial configuration exists. Hence $\rankp(S_n) = 10$.
\end{proof}

\paragraph{Scope of the computation.}
The proof gives $\rankp(S_n)=10$ for $25\le n\le32$. The general conjecture \texttt{NR-01} remains open. Already at $n=33$, rank balance permits lifts with ten facets in dimensions four and five, since $F(10,4)=35$ and $F(10,5)=42$. The proof uses McMullen's Upper Bound Theorem~\cite{McMullen1970} and the classification counts of $1{,}296$ simplicial $3$-spheres on nine vertices~\cite{AltshulerSteinberg1974,AltshulerSteinberg1976} and $322$ simplicial $5$-polytopes on nine vertices~\cite{FMM2013}.

The lower bound relies on the solver implementations. The full lower-bound argument has no Lean~4 formalization. We did not record standalone DRAT or LRAT certificates for the CaDiCaL refutations. Kissat and CaDiCaL independently checked $L=29,30$. The searches at $L=25,26,27,28$ used CaDiCaL~2.1.2. The comparisons between enumeration and CEGAR at $(28,28)$ and $(29,28)$ and the controls at $S_{16}$ and $S_{24}$ provide additional checks.

\paragraph{Ancillary Material and Independent Reproduction.}
The manuscript includes three ancillary files.
\begin{itemize}
  \item \texttt{anc/verify\_\allowbreak nr01\_\allowbreak certificates.py} uses the standard library of Python~3.10 or later (\texttt{math.lcm} and \texttt{int.bit\_count()}). We used Python~3.14. Its checks remain active under \texttt{python -O}. The program verifies the $6{,}540$ polynomial identities for the upper bounds and the control at $n=24$, checks the rational realizations and their Gale diagrams as described in Section~\ref{sec:catalog322}, and checks strict positivity, the signs on $\mathcal D_n$ and the gaps in Table~\ref{tab:gaps}. It also checks the dual upper bounds and the $576$ support entries and $1{,}504$ singleton pairs of the $S_{24}$ control. For the $395$ supplied cycles of length $29$ it checks the file digest, distinct facets of size five, ridges of size four, the embeddings under $S_9$ and canonical uniqueness. It requires exactly $395$ determinant witnesses at $n=29$ and $22{,}910$ at $(29,28)$, with no empty-support witness in either test.
  \item \texttt{anc/realizations\_\allowbreak 322\_\allowbreak Q5.json} ($167{,}207$~B, SHA-256 prefix \texttt{eedf7f6f6c94d71d}) contains integer Gale diagrams in $\Z^{9\times 3}$ and exact rational vertex coordinates in $\Q^{9\times 5}$ for all $322$ simplicial $5$-polytopes on $9$ vertices.
  \item \texttt{anc/exact\_\allowbreak cycles\_\allowbreak 29.txt} ($42{,}081$~B, SHA-256 prefix \texttt{5f1fa00ac642450e}) contains all $395$ canonical polytopal $29$-cycles together with their certified source polytope index and explicit $S_9$ vertex embedding into \texttt{anc/realizations\_\allowbreak 322\_\allowbreak Q5.json}.
\end{itemize}
The verifier tests the supplied cycles. To check that the list is exhaustive one also needs the \href{https://github.com/SamPetkov/regular-polygon-rank/tree/main/repro_bundle}{companion repository of solver programs and input data}. Its \texttt{README.md} gives the commands to regenerate the spheres, check the links, repeat the $33{,}170$ modular tests and run the two SAT solvers at $L=30$. The remaining steps enumerate the cycles for $L=27,28,29$, test the eight dropped-vertex cases and run CEGAR for $(26,26)$, $(26,25)$ and $(25,25)$. The control on sphere~$146$ should retain a single cycle.

The repository includes \texttt{exact\_rerun\_log.txt} for the link audit, Theorem~A, the $15$ limiting pairs and the $S_{24}$ control. The manifest \href{https://github.com/SamPetkov/regular-polygon-rank/blob/ae08916ad0f63705ea179b55139c53cd5863742b/repro_bundle/SHA256SUMS.txt}{\texttt{SHA256SUMS.txt}} lists $27$ files. Its SHA-256 digest begins with \texttt{f40afb46\allowbreak 74d90ffd}. The principal files are
{\small\raggedright
\texttt{src/gen\_exact\_signs.py}, \texttt{src/exact\_sign\_tables.hpp}, \texttt{src/audit\_d4\_and\_s16.py}, \texttt{src/check\_polytope\_catalog\_alignment.py}, \texttt{src/check\_3manifolds.py}, \texttt{src/d4v9\_certify.cpp}, \texttt{src/test\_s16\_control.cpp}, \texttt{src/enum\_spheres\_fast.cpp}, \texttt{src/dump\_gale\_322.cpp}, \texttt{src/audit\_n30.py}, \texttt{src/enum\_cycles\_cadical.cpp}, \texttt{src/enum\_cycles\_v2.cpp}, \texttt{src/verify\_cycles\_exact.cpp}, \texttt{src/certify\_dropped\_exact.cpp}, \texttt{src/cegar\_short\_arc\_exact.cpp}, and \texttt{data/} (\texttt{spheres\_d5\_v9.txt}, \texttt{gale\_322\_chirotopes.txt}, \texttt{realizations\_322\_Q5.json}, \texttt{exact\_cycles\_29.txt}, \texttt{cycles\_poly\_L29.txt}, \texttt{cycles\_poly\_L28.txt}, \texttt{cycles\_poly\_L27.txt}).\par}

\paragraph{AI Use and Review Disclosure.}
The proofs, solver programs, certificate generators and initial manuscript relied extensively on AI assistance. Google Gemini~4 Neon assisted with mathematical arguments, implementation, verification and drafting. OpenAI GPT-6.3 Astra helped select approaches and reviewed the arguments twice. A separate Gemini review informed the revisions. OpenAI Codex assisted with editing and consistency checks.

These reviews led us to distinguish an upper bound of $29$ vertices from its geometric attainment, and the general lower bound for $30$-gons from equality for the regular polygon. We generalized Lemma~\ref{lem:bounded}, isolated the perturbation argument in Lemma~\ref{lem:perturb}, replaced floating-point dominance tests by integer tables for all $15$ pairs and specified the domain on which those tables give the full determinant sign. We also corrected the $S_{24}$ control and vertex degree, strengthened the checks on the rational catalog, JSON inputs, Sturm intervals and length-$29$ cycles, assembled the companion archive and revised the citations to Baeckelant et al.~\cite{BVG2026} and Altshuler and Steinberg~\cite{AltshulerSteinberg1974}. The earlier methods and bounds are due to the authors cited in the text.

Samuil Petkov reviewed the mathematical statements, proof structure, verification outputs and scope of the computational evidence, and takes responsibility for the manuscript. This preprint has not undergone journal peer review.

\end{document}